\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.72in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\AncURL}{\url{https://github.com/wrenaquila7-sys/24-cell-ancillary}}
\hypersetup{pdftitle={The 24-cell conjecture for Voronoi cells of unit-ball packings},
 pdfauthor={Wren Aquila},pdfsubject={Voronoi volume in four dimensions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cW}{\mathcal W}
\newcommand{\cV}{\mathcal V}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\vol}{\operatorname{vol}_4}
\newcommand{\E}{\mathbb E}
\newcommand{\id}[1]{\texttt{#1}}
\newcommand{\proofref}[1]{\S\ref{#1}}
\title{The 24-cell conjecture for Voronoi cells\\of unit-ball packings}
\author{Wren Aquila}
\date{December 2026}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We give a computer-assisted proof of the 24-cell conjecture.
Every Voronoi cell of a packing of unit balls in \(\R^4\) has
volume at least \(8\), with equality precisely for the regular
24-cell of inradius \(1\), up to congruence.
We estimate the volume left in a ball after the nearest bisectors
cut off caps. Positive kernels on triples of directions account
for the overlaps. To control the remaining cuts we use Li's cubic
count and retain a triple remainder in his second marked row
(Hexagon 2612.02146v2, Proposition~2.1 and \S7.6).
We use Jaswal's contraction and stability estimates and the
single-pole exclusions at \(2.332\) and \(2.35194\)
(Hexagon 2612.02584v1, Lemma~5.9, Propositions~5.2 and 5.3,
Lemma~6.5 and Table~2).
Near equality we match the directions to the roots of \(D_4\)
and let the truncation radius tend to \(\sqrt2\).
We supply the volume certificates and checkers, and Lean proofs
of the local inequalities we derive from Li's formalization.
\end{abstract}

\section{Introduction}\label{intro}
Let \(\Lambda\subset\R^4\) have mutual distances at least \(2\).
For \(o\in\Lambda\) put
\[
 \cV_o=\{v\in\R^4: |v-o|\le |v-y|\text{ for all }y\in\Lambda\}.
\]
Musin \cite[\S1]{Musin} states the 24-cell conjecture as a
minimum-volume problem. We also characterize equality.

\begin{theorem}\label{main}
For every such packing and every \(o\in\Lambda\),
\(\vol(\cV_o)\ge8\). Equality holds if and only if the cell is
congruent to the regular 24-cell of inradius \(1\).
\end{theorem}

\begin{remark}[Local inputs and checks]\label{inputs}
From Li's version~2 \cite{Li} we use the inequality of
Proposition~2.1 and the positivity, identities and sign bounds
for row~II in \S7.6 and \cite{LiCode}. From Jaswal's version~1
\cite{Jas} we use Lemma~5.9, Propositions~5.2 and 5.3 and
Lemma~6.5 with two rows of Table~2 \cite{JasData}. Here \(h\)
is the upper bound on the distance to the pole and \(d\) is the
strict lower bound on the sum of the first 24 excesses. The pairs are
\((h,d)=(2.332,.084640)\) and \((2.35194,.073628)\).
Lemmas~\ref{mass} and \ref{Q}--\ref{windows}
specify the inputs and their use.

We compiled Li's development and ran its axiom audit. The
Lean files in the archive \cite{Anc} derive the finite count and inequalities
\eqref{qrow} and \eqref{prow} from that development.
For the two exclusions, the programs in the same archive check
the identity of the deposited files and the parameter substitutions.
We use Jaswal's results as cited. Section~\ref{replay} gives
the scope of these checks and of the volume replay.
\end{remark}

The bound concerns an individual centre, even in a finite packing.
For example, take the origin and twice each of the 24 unit roots
\[
 \cU=\{\pm e_i:1\le i\le4\}\ \cup\
       \{(\pm1,\pm1,\pm1,\pm1)/2\}
\]
with all signs independent. The cell at the origin is
\begin{equation}\label{regular}
 Q=\{v:\|v\|_\infty\le1,\ \|v\|_1\le2\}.
\end{equation}
Its vertices are the permutations of \((\pm1,\pm1,0,0)\), the usual
regular 24-cell. Indeed in each orthant the vertices of the clipped
unit cube have integral coordinates, and points with fewer than two
nonzero coordinates are not extreme in \(Q\). Each defining plane is
at distance one. Reflection in the centre of each orthant's unit cube
halves the cube by the sum constraint, giving volume \(8\).
Also \(Q\subset B_{\sqrt2}\) since \(|v|^2\le\|v\|_\infty\|v\|_1\).

\subsection{Background}
The local approach to packing goes back to L.~Fejes T\'oth \cite{FT}.
For comparison see Hales's work on the Kepler conjecture \cite{Hal}
and the dodecahedral theorem of Hales and McLaughlin \cite{HM}.
In dimension four lattice optimality goes back to Korkine and
Zolotareff \cite{KZ}. Musin \cite{Kiss} proved the kissing number \(24\).
The configuration of 24 contacts is unique up to isometry by
de Laat, Leijenhorst and de Muinck Keizer \cite[Theorem~5.3]{DLL}.
Li uses their kernel on pairs and identities from their exact
uniqueness certificate \cite[\S1.2]{Li}. The preprints of Li
\cite{Li} and Jaswal \cite{Jas} each report the density upper bound
\(\pi^2/16\). A density bound alone would allow one small cell to be
compensated by larger ones. Our use of these papers is entirely local.

Bhattacharjee, Bhattacharya, Mandal and Bhattacharya (BBMB) have
studied the cell problem in detail. For clarity about versions, the
abstract of \cite{BBearly} says \textquotedblleft We prove that every
Voronoi cell of a unit-ball packing of \(\R^4\) has volume at least
8\textquotedblright. The description of the change merged on
5 October 2026 \cite{BBchange} says \textquotedblleft The
conjecture itself stays open\textquotedblright. The description of
the November deposit \cite{BB} says \textquotedblleft the twenty-four-cell conjecture
and the optimality of \(D_4\) are not proved\textquotedblright, and
the abstract of \cite{BBlate} says \textquotedblleft Some configurations
with twenty-four to twenty-seven near neighbours remain open.\textquotedblright\
We use the numbering of \cite{BB}.

We follow BBMB in truncating at \(\sqrt{3/2}\) for the
\(\sqrt6\) shell and in measuring distance to the roots
\cite[Lemma~7.6 and Theorem~5.51]{BB}. Compare also their
third-order bound at unit heights \cite[Lemma~5.32]{BB}.
We give our own reduction on the number of sites. For their
arguments for at most 23 and at least 28 sites see
\cite[Theorem~7.8 and \S7.5]{BB}. Their Remark~7.32 discusses
the intermediate counts from 25 to 27.

Tomar \cite[Theorem~1.1]{Tom} treats cells for which every other
centre at distance strictly less than \(2\sqrt2\) is a contact.
His Theorem~1.2 treats 24 chosen neighbours with matching distance
at most \(2/5\) and total excess at most \(.03\), allowing further
centres. In his octahedral setting Tomar observes that only a
chordless four-cycle can cause contact-graph inclusion--exclusion
to undercount the union \cite[Lemma~7.8]{Tom}. He bounds the
overlap on such squares. For the radius in \proofref{tilting}
at most four caps are active at any point and we rule out such
squares. We use no numerical certificate from \cite{Tom}.

Musin \cite[\S3.3]{Musin} proposed semidefinite bounds for
the neighbours of a centre. We use Schoenberg's positivity of
Gegenbauer kernels on \(S^3\) \cite{Sch} and the spherical code
method of Delsarte, Goethals and Seidel \cite{DGS}. For three-point bounds we use
the matrices of Bachoc and Vallentin \cite{BV}. In
arXiv:math/0608426v2, Theorem~3.1(d) gives matrix positivity,
Theorem~3.2 the explicit formula and Corollary~3.4 the positive
sums, including the symmetrized sum over triples.
For blocks indexed by types see BBMB \cite[Lemma~4.4]{BB}.

Jaswal's matching argument \cite[\S5 and Appendix~D]{Jas} uses
level two of the hierarchy of de Laat and Vallentin \cite{DLV}.
The Gram construction in \cite[\S2.4]{DLL} gives positivity of
the zonal kernels. Proposition~2.3 there shows that the matrix
entries are polynomials in the inner products.
Jaswal credits BBMB for the set of 490 zonal polynomials and
reports checking them from the definition.
Our use of marked triples follows Jaswal \cite[\S4]{Jas} and
Li \cite[\S7]{Li}. Our marks record radial displacements so
we can include the cap volumes in the inequalities on triples.

\subsection{Plan of proof}
Sections~\ref{setup}--\ref{external} give the reduction and the exact
external inputs. Section~\ref{rowoutputs} states the three forms of
the volume certificates. We first use them as lemmas in
\S\S\ref{screen}--\ref{finish}, so that the case argument can be read
without the details of the subdivision. We start by bounding the
number of sites near the origin. Next we treat small total displacement
of the first 24 sites. Farther from equality we distinguish whether
the 25th distance is at least \(\sqrt6\). In the other case we use
two of Jaswal's exclusions and then settle the large displacements
by keeping just the angular information from the 25th site.
Sections~\ref{forms}--\ref{verify} prove the certificate lemmas,
including the continuous checks. Section~\ref{replay} describes the
archive \cite{Anc}. All terminating decimals used as bounds are exact.

\section{Distances, cuts and weights}\label{setup}
Translate \(o\) to \(0\). Write the other centres as \(d_iw_i\)
with \(w_i\in S^3\), in nondecreasing order of \(d_i\), breaking
ties arbitrarily. Disjoint open unit balls give at most \((L+1)^4\)
centres in \(B_L=B_L(0)\). Thus the ordering exists. Missing distances
are \(+\infty\), with zero cap volume and zero weight. We only take
directions and displacements of present sites. Put
\[
 \delta_i=d_i-2,\quad S_k=\sum_{i\le k}\delta_i,\quad S=S_{24},
 \qquad (p,q,r)=(d_{25},d_{26},d_{27}),\quad V=\vol(\cV_0).
\]
We use \(S\) only after ensuring that the first 24 centres exist.
An unbounded cell has infinite volume, by taking cones from points
of arbitrarily large norm over central unit three-disks.
For distinct sites, separation gives
\begin{equation}\label{kappa}
 \begin{split}
 x_{ij}=w_i\cdot w_j&\le \kappa(d_i,d_j)
       =\frac{d_i^2+d_j^2-4}{2d_i d_j}\\
 &=\frac12+\frac{\delta_i+\delta_j}{4}
   -\frac{(6+\delta_i+\delta_j)\delta_i\delta_j}{4d_i d_j}.
 \end{split}
\end{equation}
On \([2,\sqrt8]^2\), \(\kappa\) is nondecreasing and convex in each
variable separately, by differentiation.

For a truncation radius \(R\), put \(U=R^2\) and write
\[
 C_R(h)=\frac{4\pi}3\int_h^R (U-t^2)^{3/2}\dd t\quad(0\le h<R),
 \qquad C_R(h)=0\quad(h\ge R).
\]
Site \(i\) removes the cap \(v\cdot w_i>d_i/2\) in \(B_R\).
Only finitely many sites matter at any one radius. A site at
\(\sqrt6\) may remove positive volume when \(R>\sqrt{3/2}\).
Denote the volumes of intersections of two and three caps by
\(\cP_{ij}\) and \(\cT_{ijk}\). Write
\[
 B_N(R)=\pi^2 U^2/2-8-NC_R(1),\qquad
 L_0(t)=C_R(1)-C_R(1+t/2).
\]
With pair and triple sums over unordered subsets of the first \(N\)
sites define
\[
 I_N(L)=\sum_{i\le N}L(\delta_i)+\sum\cP_{ij}-\sum\cT_{ijk}.
\]
Bonferroni's inequality through order three on these sites, followed
by the union bound, gives
\begin{equation}\label{basic}
 V-8\ \ge\ B_N(R)+I_N(L_0)-\sum_{i>N}C_R(d_i/2).
\end{equation}
This bounds the volume already inside \(B_R\).

\begin{lemma}[Li {\cite[Proposition~2.1]{Li}}]\label{mass}
For \(M=\sqrt8,\ g=M-2\) and \(W(d)=((M-d)_+/g)^3\),
\(\sum_{i\ge1}W(d_i)\le24\).
\end{lemma}
We use only the inequality at unit-ball scaling. In
\id{lean/Prop21Gate.lean}, the theorem \id{prop21\_finite}
establishes finite support and passes from Li's sum over the
ambient space to a sum over any finite set of other centres.
Taking all sites within \(\sqrt8\) gives the assertion.
A second proof, \id{prop21\_via\_local}, applies the local count
directly to the finite set together with the origin.

For any \(c\ge0\) put \(F_c(d)=C_R(d/2)-cW(d)\) and
\(L_c(t)=L_0(t)-c(1-W(2+t))\). Then
\begin{equation}\label{signed}
 V-8\ge B_N(R)+(N-24)c+I_N(L_c)-\sum_{i>N}F_c(d_i).
\end{equation}
Indeed the weight charged beyond \(N\) is at most
\(24-\sum_{i\le N}W(d_i)\). In particular the sign of the constant
correction changes at \(24\).

\begin{lemma}\label{convexweight}
Suppose \(2R<M\), \(2\le l<M\) and \(3Ml-l^2\ge8U\).
For \(d\ge l\), the cap is increasing and convex as a function of
\(W(d)\), in the weak sense. Thus \(F_c(d)\le\max(0,F_c(l))\).
On \(l\le d\le h<\infty\) one may instead use
\(\max(F_c(l),F_c(h))\).
\end{lemma}
\begin{proof}
Where the cap is positive its derivative in the weight is a positive
constant times \((4U-d^2)^{3/2}/(M-d)^2\). This decreases with \(d\)
by the stated test, which improves up to \(M\). The derivative
joins zero at cap onset. Subtracting the linear function \(cW\)
preserves convexity, so the maximum is at a weight endpoint.
\end{proof}

\section{The marked and stability inputs}\label{external}
We use the versions specified in the bibliography. The first lemma
below records an intermediate consequence of the proof of Li's
angular inequality. Keeping the functions in that proof is important
for the volume estimates.

\subsection{The second marked row of Li}
Write \(T_j,U_j\) for Chebyshev polynomials of the first and second
kinds and \(Z_j(x)=U_j(x)/(j+1)\). Put
\[
 c_0=.514846,\qquad b_0=.70741,\qquad b_1=.59407,\qquad
 \gamma=b_0-b_1=.11334 .
\]
Use the two degree-16 edge polynomials \(R_e,V_e\) of
\cite[\S7.6]{Li}, in \(T_j(2(x+1)/(1+c_0)-1)\).
Precisely, use \id{EdgeII.price} and \id{Short.PriceII.V}
in \cite{LiCode}. On the 276 inner pairs put
\[
 P=\sum R_e(x_{ij}),\qquad Y=\sum V_e(x_{ij}),\qquad
 E=\sum(x_{ij}-1/2)_+ .
\]
For a triple \(T\) write \(\cW(T)\) for the polynomial in its
three cosines given by
\begin{equation}\label{pure}
 \cW(x,y,z)=\sum_{\rm cyclic} L(x,y,z)
           +77\sum_{\pi\in\mathfrak S_3}D(\pi(x,y,z)),
\end{equation}
where \(L,D\) are \id{lineTab}, \id{faceTab} of
\id{CountPurePieceII}, \id{CountPureFaceII}, respectively.
Put \(e_3=1.79764665\cdot10^{-6}\) and
\(G_*=\sum_{|T|=3}(e_3-\cW(T))/22\).

\begin{lemma}[Consequence of {\cite[\S7.6]{Li}} and {\cite{LiCode}}]\label{Q}
Let 24 unit vectors in \(\R^4\) have mutual cosines at most \(c_0\).
Take at most 54 further unit vectors of mutual cosines at most
\(3/4\), with marks \(a_e\in[0,1]\), \(n=\sum a_e^2\le1\).
Suppose each inner cosine with vector \(e\) is at most
\(b_0-\gamma a_e\). Then
\begin{equation*}\tag{Q}\label{qrow}
                   P-nY+G_*\le .000359 .
\end{equation*}
Also \(G_*\ge0\), so
\begin{equation*}\tag{P}\label{prow}
                   P-nY\le .000359 .
\end{equation*}
\end{lemma}
\begin{proof}
Both bounds are our consequences of the steps leading to
(7.3) in \cite{Li}. Write \(A_0\) for the pure sum and \(\cA,\cB\) for the mixed
sums on two inner and one further vector, and one inner and two
further vectors, respectively. They include the factors \(a_e\)
and \(a_ea_f\) in the allocation of \cite[\S7.6]{Li}. We use the
positivity \(0\le A_0+\cA+\cB\) of the combined pair kernel
enlarged by singleton features and the pivot and global forms.
We also use Li's quartet and two mixed signs. In his notation with
\(f\) the averaged face, these give
\[
 \begin{split}
 K_4(J)-\sum_{T\subset J,\ |T|=3} f(T)&\le e_4
                                      \quad (|J|=4),\\
 A(a_e)&\le\eta+e_A+a_eV_e(x_{ij}),\qquad
 B_*\le\zeta+e_B .
 \end{split}
\]
Here \(A(a_e)\) is the summand before multiplication by
\(a_e\) for each inner pair and outer singleton, and \(B_*\) is
the summand before multiplication by \(a_ea_f\) for each inner
singleton and outer pair. For these signs use \id{MixedII.left}
and \id{MixedII.right} with the bank of \id{second} and spin
table \id{table14}. The mixed signs use the nonnegative slacks
at the actual marks.
In particular the endpoint checks for \(A\) are interpolated on
the larger fixed domain before using the moving cap.
For \(m_0=7.34847\), Cauchy's inequality gives
\(\sum a_e\le\sqrt{54}<m_0\) and
\(2\sum_{e<f}a_ea_f\le53n\le m_0^2-1\). Thus
\[
 \cA\le276m_0(\eta+e_A)+nY,\qquad
 \cB\le12(m_0^2-1)(\zeta+e_B).
\]
The factor of \(V_e\) in \(A\) supplies the second copy of \(a_e\).

The pure triple before auxiliary sign slacks is
\[
 \cW(T)=22K_3(T)+\sum_{I\subset T,\ |I|=2}(K_2(I)+R_e(x_I))
                  +462 f(T)+F_*(T).
\]
Here \(F_*\) is the pure part of the allocation, distinct from \(f\).
To identify this expression with \eqref{pure}, use the witness
constructed in \id{Row.Check.cert} in \id{CountRows} of
\cite{LiCode} with row \id{second}. For the cosine array \(t\)
the kernel is \id{Kernel.canonical second.bank table14 t}.
Apply \id{second.u.instantiate} to this kernel, the further indices,
\(t\) and the marks. In \id{Forms.marked} take prices
\id{second.prices (face faceII) t}. Here \id{face faceII}
is the function on ordered arguments, and \(f\) its average
over the six orders.
As in \id{CountPureFinishII}, \id{PureII.lineValid} applied to
\id{Kernel.SpinII.poly\_eq} identifies \(L\) with
\id{Tab.piece second.profile}, namely 22 times the centre term
plus the line term. Thus the three cyclic pieces in
\id{CountPureSigns} sum to \(\cW(T)-462f(T)\).
The identity \id{PureII.faceValid} gives \(D\) for the ordered
function, so \(462f\) gives the factor
\(462/6=77\) in \eqref{pure}. The quartet bound
\id{Quartet.CertII.fourth} in \id{CountFourthII} uses the same
bank, spin table and face. Thus \(\cW\) omits the auxiliary
slack \(S_3\) in Li's \(R_3\).

Each edge lies in 22 triples and each triple in 21 quartets. Since
\(462/22=21\), the identity in \id{CountAngular} before applying
the pure bounds is
\[
 A_0+P=\frac1{22}\sum_T\cW(T)
           +\sum_{|J|=4}\left(K_4(J)-\sum_{T\subset J,\ |T|=3} f(T)\right).
\]
Using the preceding inequalities (see also \id{CountMarked} and
\id{CountMarkedII}) gives
\[
 P-nY+G_*\le \varepsilon_{\rm II}
 :=92e_3+10626e_4+276m_0(\eta+e_A)+12(m_0^2-1)(\zeta+e_B).
\]
Here \(e_4=\id{Costs.feeII}<3.82118\cdot10^{-11}\),
\(e_A=8.71133285\cdot10^{-8}\), \(e_B=2.44577281\cdot10^{-8}\),
and the two entries of \id{CountEdgeII} are
\[
 \eta=2660087006773577/2^{84},\qquad
 \zeta=404746875406705/2^{80}.
\]
Exact rational comparison gives
\[
 .000358517814388<\varepsilon_{\rm II}<.000358517814389<.000358518 .
\]
This proves \eqref{qrow} without using a sign for the pure triple.
Li's triple sign \id{IIPure.purePass} gives \(\cW\le e_3\)
and hence \(G_*\ge0\), proving \eqref{prow}. We also check this
polynomial sign directly on the Gram domain in \proofref{verify}.
The scalar conclusion (7.3) alone would lose the remainder needed
in \eqref{qrow}.
\end{proof}

In \id{lean/QPNamedA.lean}, \id{secondData} fixes the witness
and \id{rhs} is the expression for \(\varepsilon_{\rm II}\).
In \id{lean/QPNamed.lean}, \id{secondCheck} supplies the four
sign checks for this face. The theorems \id{Q\_named} and
\id{P\_named} have right side \id{rhs}, and
\id{W\_named\_tables} gives \eqref{pure} on each inner triple.
The hypotheses in \id{Hyp} concern only the two disjoint index sets, their
sizes, realization by unit vectors, cosine bounds and marks.
Thus the further directions can be chosen as in \proofref{rotate}.

\subsection{Stability and two exclusions}
A labelling assigns \(u_{\sigma(i)}\) to \(w_i\), where
\(\sigma\) is a bijection of the 24 indices and
\(\cU=\{u_1,\ldots,u_{24}\}\). Put
\[
 t_\sigma=\min_{A\in O(4)}\sum_i|w_i-Au_{\sigma(i)}|^2,\qquad
 D_{\min}=\min_\sigma\sqrt{t_\sigma}.
\]
Here and below adjacency means inner product \(1/2\) at the roots.

\begin{lemma}[Jaswal {\cite[Lemma~5.9]{Jas}}]\label{contraction}
For distinct \(y_1,\ldots,y_n\in S^{k-1}\), \(k\ge3\), let
\(\ell(y_i,y_j)=\arccos(y_i\cdot y_j)\). Given \(\eta_i\ge0\),
\(\eta=\sum_i\eta_i\), there are \(y_i'\) on this sphere with
\[
 \ell(y_i,y_i')\le\eta,\qquad
 \ell(y_i',y_j')\ge\frac{\ell(y_i,y_j)+\eta_i+\eta_j}{1+\eta/\pi}
 \quad (i\ne j).
\]
\end{lemma}

\begin{lemma}[Jaswal {\cite[Propositions~5.2 and 5.3]{Jas}}]\label{capture}
For 24 unit vectors in \(\R^4\) of mutual cosines at most \(1003/2000\),
one has \(D_{\min}\le3/5\). For any 24 unit vectors with a labelling
\(\sigma\) such that \(x_{ij}\le318/625\) on adjacent labels and
\(t_\sigma\le3/4\), one has \(t_\sigma<.0598\).
\end{lemma}
The second assertion is the capture estimate. It enters also in the
proof of the first, in the passage from an energy bound to a labelling
\cite[Proposition~5.5 and Appendix~D]{Jas}.\footnote{In the
notation of that appendix, if a transversal row is
\(v_i=\eta_i w_i\) with \(\eta_i=\pm1\), use
\(-\eta_i w_{i'}\) for its partner row in \(W'\) in (D.4).
Then \(\|W'-\tilde V\|_F^2=2\Sigma\), and undoing the signs
assigns opposite roots to the partners. In the proof of Lemma~D.4
the estimate \(\sum_i a_i^2\le A^2\) follows from
\(\|(a_i)_i\|_2\le E+\|(S_{ii})_i\|_2\le E+r=A\),
since \(S=R^\top R\succeq0\) and \(r=\operatorname{tr}S\).}

\begin{lemma}[Jaswal {\cite[Lemma~6.5 and Table~2]{Jas}}]\label{windows}
Let \(I=2.11525\). For 24 sites of norms in \([2,I]\) and one
further site of norm in \([2,h]\), all mutually separated by at least
\(2\), the sum of the first 24 excesses exceeds \(d\) in either row
of the following table.
\[
\begin{array}{cccc}
 h&d&a&b\\ \midrule
 2.332&.084640&.021160&.011888\\
 2.35194&.073628&.018407&.009872
\end{array}
\]
\end{lemma}
\begin{proof}
The imported data \cite{JasData} exclude unit directions and marks
\(0\le u_i'\le1,\ \sum u_i'=1\) with
\[
 x_{ij}\le1/2+a(u_i'+u_j'),\qquad x_{i*}\le h/4+bu_i'.
\]
The pole \(*\) has mark zero. These two rows have no count condition.
For Lemma~6.5 take \(N=24,\ \bar u=1\). Both have \(d<I-2\),
\(a=d/4\) and \(d(1+(4-h^2)/(4+2d))\le2hb\).
Indeed, if \(S\le d\), increase the marks \(\delta_i/d\) within
\([0,1]\) to have sum one. Equation~\eqref{kappa} gives the first
cosine test and the second follows from
\begin{equation}\label{secant}
 \kappa(2+t,h)=h/4+\frac{t}{2h}
              \left(1+\frac{4-h^2}{4+2t}\right)
\end{equation}
by monotonicity, with \(0\le t\le d\). This contradicts the excluded
system. The lower endpoint in a data filename places no lower
restriction on the pole beyond \(2\).
\end{proof}

\section{What the volume certificates give}\label{rowoutputs}
Each row is specified by a JSON file, referred to by its stem.
A row consists of two parts. A pointwise inequality on three directions
contains the geometry of cuts. A summation using positive semidefinite
matrices turns it into a bound on \(I_N\) or its analogue with an
extra site. The following three lemmas state the bounds we will use.
Their proofs are given together in \S\S\ref{forms}--\ref{verify}.
Here \(J\) in a data file denotes \id{scale}.

\begin{lemma}[Independent displacement intervals]\label{boxrow}
For a row in \id{wide} take its \(N\), \(\Delta=\id{limit}/1000\),
\(c=\id{c}\), \(R=\id{R}\) (default \(1.26\)),
\(\eta=\id{pen}\), \(\lambda=\id{lam}\) (both default to zero).
Suppose \(0\le\delta_i\le\Delta\) for \(i\le N\).
The rows beginning with \id{x} or \id{t} require also that a
25th site be present with \(p\le\id{hi}\). Then
\begin{equation}\label{boxres}
 I_N(L_c)\ \ge\ \frac{N(N-1)}{20}\ell+
                 \eta\sum_{i\le N}\delta_i(1-\lambda\delta_i).
\end{equation}
Here \(\ell=\id{L0}\) except in the \id{x} and \id{t} rows, where
\(N=24\) and \(\ell\) is the sum of the first two \id{free} entries
divided by \(J\). The four rows in \id{prefix} satisfy the same formula
with \(R=1.26,\ c=\lambda=0,\ \ell=\id{L0}\) and
\(\eta=\id{pen}\), with \(N\) and \(\Delta\) read as above.
These four rows need only the individual interval conditions.
\end{lemma}
In particular the 25th site in an \id{x} or \id{t} row still costs
\(F_c(p)\) in \eqref{signed}. There is no upper bound on the sum
of displacements in this lemma.

\begin{lemma}[An optional 25th cut]\label{polerow}
For a file in \id{pole} let \(a=\id{delta}, R=\id{R}\), \(S\le a\)
and \(s=S/a\). Except in \id{j90}, \id{i103}, \id{i123}, require a
25th site with \(p\le h=\id{hi}\). Write \(\ell_0,\ell_1\) for
the first two \id{free} entries divided by \(J\). With \(v,z\) the
univariate bounds in \eqref{supports} below, put
\[
 A(S)=B_{24}(R)+27.6\big[\ell_0+\ell_1+
             (s-1)(v+z\widehat s)\big],\qquad
 \widehat s=\begin{cases}s&z\le0,\\1&z>0.\end{cases}
\]
Then
\begin{equation}\label{poleres}
 V-8\ge A(S)-\sum_{i\ge25}C_R(d_i/2).
\end{equation}
\end{lemma}
The cut at \(p\) contributes lens and triple terms to the mixed
rows. Its full single cap at the actual height is charged once, as
part of the sum in \eqref{poleres}. A file's \id{lo} is used only in
a bound for a triple at \(h\). It need not be a lower bound on \(p\).

\begin{lemma}[Inner cuts with edge polynomials]\label{distrow}
For a volume row in \id{distant} use \(R=\id{radius}/1000\),
\(a=\id{limit}/1000\), \(S\le a,\ s=S/a\).
Write \(\alpha,t,\sigma,\lambda\) for \id{price}, \id{n},
\id{bonus}, \id{lam}, respectively, with missing terms zero.
For \id{tight16} take \(R=1.30,\ a=.059,\ \lambda=.0195\).
Use the integers \(L,V',m_0,m_1\) from \id{L}, \id{V}, \id{m0},
\id{m1}. Write \(V_{24}(R)\) for the volume in \(B_R\) after
just the first 24 cuts. Then
\begin{align}
 A(S)&=B_{24}(R)+\frac{27.6}J
    \left[L+\frac{V's}{8}+
        \frac{(s-1)(m_0+m_1s/12)}{22}\right],\label{da}\\
 V_{24}(R)-8&\ge A(S)+\lambda E-\alpha(P-tY+\sigma G_*).
 \label{dres}
\end{align}
\end{lemma}
Here \(\sigma\in\{0,1\}\) and \(\alpha\ge0\). Both functions
denoted by \(A\) are concave on their stated intervals, since
\(m_1\le0\) in \eqref{da}. These lemmas use only the geometry and
coefficient data. We use Lemmas~\ref{mass} and \ref{Q} when
deducing bounds for the whole cell.

\subsection{Charging the remaining caps in Lemma~\ref{polerow}}\label{slots}
On a rectangle \(l\le p\le h',\ x\le S\le y\le a\), suppose also
\(q\ge q_0\), using \(q_0=2\) if no further bound is known.
For the three ordinary-only rows \(h'\) can be infinity. Set
\[
 w_1=W(l),\quad w_2=W(\max(l,q_0)),\qquad
 H_R(w)= C_R\big((M-gw^{1/3})/2\big).
\]
In our applications \(0<w_2\le w_1<1\), and
Lemma~\ref{convexweight} applies from \(l\). By convexity of \(W\)
and Lemma~\ref{mass},
\begin{equation}\label{budget}
 \sum_{i\ge25}W(d_i)\le24\left[1-\left(1-\frac{S}{24g}\right)^3\right].
\end{equation}
Use an upper tangent \(b(S)\) to this concave function, at zero
(giving \(3S/g\)) or at \((x+y)/2\), as specified below.
If \(b\le w_1\) subtract \(H_R(b)\) from \(A(S)\). Otherwise write
\(b-w_1=jw_2+u\), \(j=\lfloor(b-w_1)/w_2\rfloor\), and subtract
\begin{equation}\label{bill}
            H_R(w_1)+jH_R(w_2)+H_R(u).
\end{equation}
Indeed filling the first slot and then as many of the equal smaller
slots as possible majorizes any allowed list of weights. One can
append zeros and fill unused budget since the cost is nondecreasing.
Convexity and \(H_R(0)=0\) give the asserted upper bound on the cost.
Between consecutive changes in the number of full slots the resulting
volume bound is concave in \(S\). We test both endpoints and
\emph{every} interior solution of \(b(S)=w_1+jw_2\), \(j\ge0\).
For instance the row \id{p90} below changes at \(S\) near \(.07929\).

\section{The number of close centres}\label{screen}
In this section we derive necessary conditions for \(V\le8\).
We give the exclusions in the order used. All lower bounds on surplus in the
tables are strict lower bounds on \(V-8\). All tested intervals
include both endpoints. The arithmetic for this section is in
\id{scalar/screens.py}.

\begin{proposition}\label{remaining}
If \(V\le8\), then
\[
 d_{28}>2.45,\qquad p>2.31,\qquad q>2.406,\qquad d_{24}<2.33 .
\]
\end{proposition}
\begin{proof}
Start with \(d_{28}\le2.45\). Use the following \id{wide} rows of
Lemma~\ref{boxrow} in \eqref{signed}, with \(N=28,\ R=1.26\)
and \(\eta=0\).
\[
\begin{array}{ccccc}
 d_{28}&\text{row}& c&\ell&\text{surplus}\\ \midrule
 {}[2,2.10]&\id{e28}&.207&.013632159917&.01284189\\
 {}[2.10,2.22]&\id{d28}&.182&.016184972491&.00933820\\
 {}[2.22,2.30]&\id{b28}&.140&.020660548074&.01051496\\
 {}[2.30,2.45]&\id{c28p}&.100&.024682933555&.00256113
\end{array}
\]
The upper endpoint supplies \(2+\Delta\), the lower endpoint a floor
for \emph{all} later sites. At these floors from \(2.10\) onwards,
\(F_c\le0\) by Lemma~\ref{convexweight} and the endpoint test.
For \id{e28}, \(C_R(1)<c\) and \(L_c(t)\ge0\) through \(t=.10\)
by the single-site check in \proofref{widegeom}. This covers the
initial interval as well. The bound is \(B_{28}(R)+4c+37.8\ell\).
Thus \(d_{28}>2.45\).

Next take the first applicable line of the table below. The first
five use the same lemma with \(N=27,26,26,25,23\), respectively,
and \(\eta=0\).
\[
\begin{array}{lcccc}
 \text{condition}&\text{row}&R&c&\text{surplus}\\ \midrule
 r\le2.36&\id{a27p}&1.26&.06485&.00707627\\
 q\le2.375&\id{c26p}&1.26&.05609&.00097143\\
 q\le2.406&\id{h26pp}&1.278&.07707&.00037456\\
 p\le2.31&\id{h31pp}&1.28&.10474&.00102881\\
 d_{24}\ge2.33,\ d_{23}\le2.23&\id{h23}&1.242&.02710&.00136539\\
 d_{24}\ge2.33,\ d_{23}\ge2.23&\text{caps}&1.215&.0048&.00825965
\end{array}
\]
The selected distances are bounded by the indicated threshold on
\(d_N\). We give the later costs explicitly. Use
\(F^+(l)=\max(0,F_c(l))\) only at floors satisfying
Lemma~\ref{convexweight}. In the first line every later site is
beyond \(2.45\), and \(F^+(2.36)=0\). In the next two lines
\(F^+(2.375)=0\) and \(F^+(2.406)=0\), respectively. Only site 27
can cost extra. In \id{c26p} charge \(F^+(2.36)<.001582790\).
In \id{h26pp} the preceding test failed, so \(r\ge q>2.375\)
and we charge \(F^+(2.375)<.003597281\).
The 28th-distance test is essential to this reasoning. A lower
bound on \(r\) alone does not bound the number of sites in the
interval being charged.

For the last three lines the respective prices give
\(F^+(2.375)=0\) and \(q>2.406\). Thus \id{h31pp} needs no extra
charge and \id{h23} pays at most \(2F^+(2.33)\) for sites 24 and 25.
The last line follows from the union bound and Lemma~\ref{mass},
with lower bound
\[
 \pi^2 R^4/2-8-24c-22F^+(2)-F^+(2.23)-2F^+(2.33).
\]
This includes fewer than 24 sites, even an empty list. Each line
contradicts \(V\le8\), proving the proposition.
\end{proof}

For a concrete illustration of the order of the tests, there can be
28 sites all at \(2.376\). Use the following unit directions, with
\(a=5/8,\ b=\sqrt7/8,\ i=1,2,\ j=3,4\), and independent signs,
\[
 (\pm a,\pm a,b,b),\qquad
 \pm(3/5)e_i\pm(4/5)e_j,\qquad
 (0,0,\pm1,\pm1)/\sqrt2,\qquad \pm e_i .
\]
The largest cosine is \(16/25\) by inspection
(\(3/8+\sqrt7/10<16/25\) between the first two groups).
Thus squared separation is at least \(18(2.376)^2/25>4\).
The \id{h26pp} constant before later debits is below \(.003972\),
whereas each of two later sites would cost more than \(.00346\).
The first table handles this configuration directly.

When \(V\le8\), Proposition~\ref{remaining} guarantees that the
first 24 sites exist and have norms below \(\sqrt6\). In this case
exactly 24 distances are strictly below \(\sqrt6\) if
\(p\ge\sqrt6\), including \(p=\infty\). The next two sections cover
\(0\le S\le.059\) on both sides of this threshold.

\section{Small displacement and equality}\label{small}
\begin{proposition}\label{near}
If \(0<S\le.018\), then \(V>8+.003S\). At \(S=0\) the cell
is congruent to \(Q\).
\end{proposition}
We give details because the margin here goes to zero. The finite
linear algebra and the one-variable comparisons in the proof are
checked by \id{scalar/small.py}.

\subsection{Matching the directions}
We first show that \(D_{\min}\le2S\). By \eqref{kappa},
\(x_{ij}\le .5+(\delta_i+\delta_j)/4\le.5045<1\) for \(i\ne j\),
so the 24 directions are distinct. As in the proof
of \cite[Lemma~5.8]{Jas}, apply Lemma~\ref{contraction} with
\(\eta_i=1.1565\delta_i/4\). Indeed the derivative of arcsine is
increasing and convex on \([.5,.5045]\), with endpoint bounds
\(1.1548,1.1582\). The mean of the bounds controls every secant
slope from \(.5\). Thus the original angles are at least
\(\pi/3-\eta_i-\eta_j\), and after the motion they are at least
\((\pi/3)/(1+\eta/\pi)\), with \(\eta\le.00520425\).
The increase of cosine from \(1/2\) at this lower bound is at most
\(\sqrt3\,\eta/(6(1+\eta/\pi))<.0015\).

By Lemma~\ref{capture} the moved points have a labelling within
\(.6\). Undoing the motion leaves a labelling within
\(.6+\sqrt{24}\eta<.626\) in the original code. Its squared error
is less than \(.75\) and the original adjacent cosines are at most
\(.5045<318/625\). The second assertion of Lemma~\ref{capture}
gives \(D=D_{\min}<\sqrt{.0598}<.245\).

We now use the contact argument of \cite[Lemma~5.4]{Jas},
following the stress and hexagon calculations of
\cite[Lemmas~5.50, 7.55 and proof of Theorem~7.56]{BB}.
Cohn, Jiao, Kumar and Torquato \cite[Proposition~3.3]{CJKT}
show that the \(D_4\) root system is infinitesimally jammed.
Take the optimal labelling and
frame and absorb both into \(u_i\). Put
\(e_i=w_i-u_i,\ \alpha_i=|e_i|^2,\ A=\sum_i\alpha_i^2\).
On the 96 edges \(\mathcal E\) of adjacency put
\[
 (Me)_{ij}=(u_j-u_i/2)\cdot e_i+(u_i-u_j/2)\cdot e_j ,
\]
where \(M\) here denotes a linear map. For the orthogonal projection
\(\Pi\) onto the radial fields and infinitesimal rotations the exact
matrix test is
\begin{equation}\label{contact}
             48(M\tr M-I+\Pi)\succeq0.
\end{equation}
To reproduce it, form \(4M\) from the doubled roots. Use one vector
\(2u_i\) in each separate coordinate block and the six fields obtained
by applying the elementary skew matrices to all \(2u_i\). These
vectors are mutually orthogonal, of squared norms \(4\) and \(48\),
respectively, and \(M\) kills each of them. Thus the matrix in
\eqref{contact} is integral. Symmetric elimination with exact
division gives 37 positive pivots and zero remaining rows. The code
also groups each edge \(ij\) by
\(\{\pm u_i,\pm u_j,\pm(u_i-u_j)\}\). There are 16 groups of six,
and the six rows in each group sum to zero.

By first variation of the optimal frame \(e\) is orthogonal to
rotations. Since \(u_i\cdot e_i=-\alpha_i/2\), its radial component
has squared norm \(A/4\). In each nonzero group there are at most
five positive entries of \(Me\). Their sum equals the sum of the
absolute negative entries. Hence by Cauchy's inequality
\[
 D\sqrt{1-D^2/4}\le\|Me\|_2\le\sqrt6\,\|(Me)_+\|_2.
\]
On edges \(Me=x-1/2+\rho\), with
\(\rho_{ij}=(\alpha_i+\alpha_j)/4-e_i\cdot e_j\).
Using degree eight and \(2\sum_{\mathcal E}\alpha_i\alpha_j\le D^4-A\)
gives
\[
 \|\rho\|_2\le\tfrac14\sqrt{7A+D^4}+\sqrt{(D^4-A)/2}
 \le\sqrt{15/14}\,D^2.
\]
The last inequality is Cauchy's inequality with squared lengths
\((7A+D^4)/8\) and \(7(D^4-A)/8\).
By \eqref{kappa} the positive part of \(x-1/2\) on edges has norm
at most \(\sqrt8\,S/4\), summing the norms contributed by individual
vertices. Consequently
\[
 D\left(\sqrt{1-D^2/4}-2.536D\right)\le\sqrt3 S .
\]
The left side is concave and exceeds \(\sqrt3(.018)\) at both
\(.04\) and \(.245\). Thus \(D<.04\), where the parenthesis exceeds
\(\sqrt3/2\). This proves \(D\le2S\).

\subsection{The zero case and the truncation}
If \(S=0\), the directions are the roots. For every unit \(z\),
\[
 \max_{u\in\cU}z\cdot u=\max(\|z\|_\infty,\|z\|_1/2)\ge1/\sqrt2 .
\]
Separation from \(2\cU\) forces every further norm to be at least
\(2\sqrt2\), since \(\kappa(2,d)=d/4\). None of these sites cuts
\eqref{regular}, even at equality of the norm.

Suppose \(0<S\le.018\). For the rest of this section set
\[
 b=\sqrt S<.135,\qquad U=R^2=2-b,\qquad c=.5+S/4 .
\]
No further site has norm at most \(2R\). We adapt the quartic
minorant in the proof of \cite[Corollary~7.30(ii)]{BB} to the
present radius. Take \(t=R/2,\ a=1/\sqrt2-t\) and a unit vector \(z\).
The twelve absolute projections \(p'\) on the root lines satisfy
\(\sum(p')^2=3,\ \sum(p')^4=3/2\) by expansion. With
\(\gamma'=2\sqrt2 a-4a^2,\ \beta=\sqrt2 a-\gamma'\), we have
\[
 (p'-t)_+^2\ge\beta(p')^2+\gamma'(p')^4 .
\]
Indeed \(\beta+\gamma't^2=-2a^2(1-3\sqrt2 a+2a^2)<0\).
On \([t,1]\) the difference has a double root at \(1/\sqrt2\).
After division by its square factor the quadratic is concave and
positive at the endpoints, using \((1-t)^2>\sqrt2 a\) at \(1\).
Summing gives \(\|((z\cdot u_i-t)_+)_i\|_2\ge\sqrt6\,a\).
If a further centre in direction \(z\) had norm at most \(2R\),
\eqref{kappa} would imply \(z\cdot w_i\le t+.1\delta_i\) by
\(\partial_1\kappa(d,2R)<.1\) on \([2,2.018]\). This gives
\[
 \sqrt3\,b/4\le\sqrt6\,a\le D+.1S\le2.1S ,
\]
which is impossible.

The loss from cutting \(Q\) down to \(B_R\) is less than \(1.14S^2\).
Outside \(B_R\) the two largest absolute coordinates must sum to more
than \(3/2\). Otherwise, with maximum \(x\le3/4\), the squared norm
is at most \(2x\), and for \(3/4\le x\le1\) it is at most
\(x^2+(3/2-x)(2-x)\le3/2\).
At each of the 24 signed corners write the deficits of these two
coordinates from one as \(s z,s(1-z)\), and the other absolute
coordinates as \(s u,s v\), where \(u+v\le1,\ s<1/2\).
The squared norm is at most \(2-2s+2s^2\), so
\(s<b/(1+\sqrt{1-2b})\). The Jacobian is \(s^3\).
Counting four signs for the remaining coordinates and integrating
over the unit interval and the triangle gives loss at most
\(12[b/(1+\sqrt{1-2b})]^4<1.14S^2\).

\subsection{Tilting the planes}\label{tilting}
First use all 24 planes at height one. Subtract the single caps,
add the lenses on \(\mathcal E\), and subtract just the triples on
triangles of this graph. This gives a lower bound for the remaining
volume, exact at the roots. Indeed, at any point of \(B_R\) the
active normals have projection at least \(1/R\) along its direction.
Their projections to the perpendicular three-space have pairwise
negative inner products since \(cU<1\). There are at most four,
since an affine dependence would give equal convex combinations
of disjoint sets with negative mutual inner product. A zero projection
allows no other active normal. For one to four vertices the number
of vertices minus edges plus triangles is at least one except for a
four-cycle without chords, as is seen by counting by number of
edges. This is the square in \cite[Lemma~7.8]{Tom}.
The two missing pairs in such a cycle have root cosines at most zero,
so their new cosines sum to at most \(2D\). The sum of the four
normals would have squared norm at most
\[
 4+8c+4D\le8+10S<8+4b\le16/U,
\]
contradicting its projection. At the roots nonedges cannot overlap
and there is no four-clique.

For unit heights the lens \(\cP(x)\) is convex up to \(c\), with
\[
 \cP'(x)=\frac{\pi}{4\sqrt{1-x^2}}(U-2/(1+x))_+^2
\]
on the active range, by \eqref{lensder} below. The neighbours of
\(u_i\) sum to \(4u_i\), so
\(\sum_{\mathcal E}(x_{ij}-.5)=-2D^2+\sum_{\mathcal E}e_i\cdot e_j
\ge-6D^2\).
By the tangent at \(.5\) the lens loss is at most
\[
 6\cP'(.5)D^2\le24\frac{\pi}{2\sqrt3}(2/3-b)^2 S^2
                  <9.68(1-1.5b)^2 S^2 .
\]

For a triangle, increasing any cosine increases the volume weakly
by \eqref{trider} below. Throughout the coordinate paths the
cosines lie in \([.5-\sqrt2 D,c]\), with Gram determinant at least
\(1-3c^2>0\). We may therefore discard negative changes. For
\(x,y,z\in[.5,c]\) put
\[
 H=\frac{1-4c/3}{\sqrt{1-4c^2/3}},\qquad A_0=U-2/(1+c).
\]
The lower integration endpoint in \eqref{trider} at unit heights is
\[
 \frac{1-(y+z)/(1+x)}
 {\sqrt{1-(y+z)^2/(2(1+x))-(y-z)^2/(2(1-x))}}\ge H .
\]
Drop the squared difference and use that the resulting quotient
increases in \(1+x\) and decreases in \((y+z)/2\) here.
The squared radius there is at most \(A_0\), so substitution
\(u=A_0-v^2\) gives an upper bound on each partial derivative of
\[
 \frac{2(A_0-H^2)^{5/2}}{15\sqrt{1-c^2}\,H}.
\]
Every edge lies in three triangles and
\(\sum_{\mathcal E}(x_{ij}-.5)_+\le2S\) by degree eight. Multiply
this derivative bound by \(6S\). To simplify, use
\[
 H^2\ge1/6-5S/16,\quad
 (1-c^2)H^2\ge(1-2.3S)/8,\quad A_0-H^2\le.5-.90b .
\]
The first two follow by clearing denominators, the third by
\(A_0\le2/3-b+2S/9\). Since \((1-2.3S)^{-1/2}\le1+1.5S\)
and \((1-1.8b)^2\le1-3b\), the triple loss is at most
\[
 .4(1-1.8b)^{5/2}(1+1.5S)S\le(.4-1.2b+.6S)S .
\]

\subsection{Raising the planes}
For each \(i\) take the slab at axial height
\(1<t\le1+\delta_i/2\) along \(w_i\), of transverse radius
\(r(t)=(1-ct)/\sqrt{1-c^2}\).
It respects all other planes even at height one since
\((1-xt)/\sqrt{1-x^2}\) decreases in \(x\le c\) for \(-1<x\),
and an antipodal plane is harmless. The slabs have disjoint
interiors and lie in the ball by
\(t^2+r(t)^2\le(1+S/2)^2+1/3<U\).
Integrating three-disk volumes and using Jensen's inequality at
each midpoint gives a gain at least
\[
 \frac{2\pi}3 S\, r(1+S/4)^3\ge
 \frac{2\pi}{9\sqrt3}(1-.76S)^3 S\ge(.403-.92S)S .
\]
Here \(1-c(1+S/4)\ge(1-.76S)/2\).
Subtracting all losses gives
\[
 \frac{V-8}{S}>
 .003+b\left[1.2-b\{2.66+9.68(1-1.5b)^2\}\right]>.003 .
\]
The subtracted expression in the bracket increases up to \(.135\),
where it is \(1.1902329675\). This proves Proposition~\ref{near}.

\section{From .018 to .059}\label{price}
\begin{proposition}\label{transition}
For \(.018\le S\le.059\) the full cell satisfies \(V>8.000030\).
\end{proposition}
Here the small differences between cap volumes make it useful to
measure exterior sites by the squared marks in Lemma~\ref{Q}.
The price assigned to an exterior direction will depend on an upper
bound for \(S\). All calculations in this section use the first 24
directions without moving them.

\subsection{Two edge bounds}
Let \(S\le y\le.059\). The inner cosines are at most
\(.5+y/4\le.51475<c_0\). We have
\begin{equation}\label{eb}
 E\le9S/4,\qquad P-Y\ge .135949-kE,\qquad Y\ge-.155143 ,
\end{equation}
where \(k=1\) suffices, and we use smaller \(k\)'s on the intervals
indicated below. For the first bound we give Li's argument
\cite[\S2.3(iii)]{Li}. Fix an inner vector. Project
the neighbours of cosine greater than \(.5\) onto the perpendicular
two-sphere, normalizing the projections. Their mutual cosines are
at most
\[
 \frac{c_0-u v}{\sqrt{(1-u^2)(1-v^2)}}\le t_0=(4c_0-1)/3
\]
by monotonicity in \(u,v\in[.5,c_0]\). The polynomial
\((z-t_0)(1+z)(z+.6)^2\) has positive Legendre coefficients
and its value at one is less than ten times its constant Legendre
coefficient. Sum over ordered pairs including repetitions. Positivity
by the addition formula and the off-diagonal sign give at most nine
such neighbours. Now sum \eqref{kappa}.

For the other two bounds we use the edge comparison and zonal
minorant of \cite[\S7.6]{Li}, strengthening the comparison on
shorter intervals. The program \id{scalar/price.py} checks
\[
 \begin{aligned}
 R_e(x)-V_e(x)+k(x-.5)_+&\ge .135949/276
                       &&(-1\le x\le .5+y/4),\\
 V_e(x)+.155143/276&\ge\sum_j\theta_j(Z_j(x)+1/23)
                       &&(-1\le x\le c_0).
 \end{aligned}
\]
Here \(\theta_j\) are the nonnegative coefficients in \id{PriceII}
at \(j=1,2,3,4,5,11,15,21\). The diagonal correction \(1/23\)
makes the sum on unordered pairs nonnegative. The checks use rational
Bernstein coefficients, splitting at \(.5\) for the first inequality.

For any auxiliary system satisfying Lemma~\ref{Q} it follows that
\[
 (1-n)(-Y)\ge .13559-kE\ge C_y:=.13559-9ky/4>0 .
\]
In particular, with \(v_0=.155143\),
\begin{equation}\label{allow}
 n\le N_y=1-C_y/v_0<1,\qquad
 \frac{C_y}{1-n}\le-Y\le v_0,\qquad
 E\ge\frac{(.13559-v_0(1-n))_+}{k}.
\end{equation}
This includes the empty auxiliary system.

\subsection{Moving auxiliary directions}\label{rotate}
In a simultaneous test choose \(R_*\) to be the largest radius of
the rows under consideration. Use every exterior site of norm
\(d\le2R_*\), where \(2R_*\le2.66\).
Write \(d'=\max(d,2.4)\). For \(m=2+y\) we can give this site
squared mark
\begin{equation}\label{priceeq}
 n_{d'}=\left(\frac{b_0-\kappa(m,d')}{\gamma}\right)^2
\end{equation}
by separation. Indeed \(b_1<\kappa(m,2.4)\le\kappa(m,2R_*)<b_0\)
in these tests. For some intervals with \(y\le.050\) we can use
\(m=2+.55y\) in the same formula, by changing only the auxiliary
directions.

To prove this, put
\[
 s=d'/4,\quad r'=\kappa(2+y,d'),\quad b=\kappa(2+.55y,d').
\]
Every inner projection on the physical direction is at most \(r'\).
Any two sum to at most \(r'+s\) since their displacements share
the bound \(y\) and \(\kappa\) is increasing and convex.
We claim
\begin{equation}\label{asin}
             2\arcsin b\ge\arcsin r'+\arcsin s .
\end{equation}
In fact \(r'<.68,\ r'-s\le g_0=.05/4.8\), and \eqref{secant} gives
\[
 \frac{b-s}{r'-s}\ge
 \rho=.55\,\frac{1-(2.66^2-4)/4}{1-(2.66^2-4)/4.1}.
\]
Use the lower numerator factor at zero displacement and the upper
denominator factor at \(.05\), then monotonicity of their quotient
in \(d'\). The squared ratio of the extreme arcsine derivatives
is at most \(1+2(.68)g_0/(1-.68^2)<4\rho^2\).
In particular \(\rho>1/2\). The mean value bounds now give
\eqref{asin}.

If the largest projection \(X\) exceeds \(b\), turn the direction
away from its maximizer by \(\arcsin X-\arcsin b\). For any other
projection \(Z\), first replace it by \(r'+s-X\in[s,r']\).
Convexity of arcsine there gives
\[
 \arcsin X+\arcsin Z\le \arcsin r'+\arcsin s .
\]
This also treats \(Z<0\). Arcsine of a projection is \(\pi/2\)
minus spherical distance, so it increases by at most the turning
angle. All projections now satisfy the cap \(b\). The chord
displacement is at most \(g_0/\sqrt{1-.68^2}\). By separation the
mutual cosines after all turns are bounded by
\[
       1-2/2.66^2+2g_0/\sqrt{1-.68^2}<3/4.
\]

For either choice of \(m\) the checker verifies \(54n_{2R_*}>1\).
If the total squared mark reached one, at most 54 sites would
suffice to reach one. Scaling their marks down to squared sum one
weakens the mixed restrictions and contradicts \eqref{allow}.
Consequently there are fewer than 54 sites in this test and
\eqref{allow} applies to the whole sum \(n\). When we start without
a lower bound on \(p\), the check also gives \(N_y<n_{2.4}\).
There are then no sites at or below the clamping threshold.

\subsection{From price to volume}
For a radius \(R\le R_*\) the cap cost at price \(z\) is zero up to
\(n_{2R}\). Above this value it is
\[
 H(z)=C_R(d/2),\qquad
 b=b_0-\gamma\sqrt z,\quad d=mb+\sqrt{m^2b^2-m^2+4}.
\]
The formula inverts \eqref{priceeq} on the relevant interval.
This cost is increasing and convex. In fact its derivative in \(z\)
is a positive constant times
\[
 \frac{(4U-d^2)^{3/2}}{(b_0-K(d))K'(d)},\qquad K(d)=\kappa(m,d).
\]
The logarithmic derivative in \(d\) is nonpositive, by \(K''\ge0\),
\(b_0-K(d)\ge(2R-d)K'(d)\) and \(2R+d\le3d\). The derivative in
\(z\) vanishes at onset. With distance floor \(p_0\) put
\(u=n_{p_0}\), taking \(p_0=2.4\) in the clamped test. As in
\eqref{bill} an upper bound on all exterior costs is
\[
 J_R(n)=j C_R(p_0/2)+H(n-ju),\qquad j=\lfloor n/u\rfloor.
\]
The price sum is common to all the radii used together, including
the prices of sites beyond onset for a smaller ball.

On \(x\le S\le y\) and \(l\le n\le h\le N_y\),
Lemma~\ref{distrow}, \eqref{qrow} and \eqref{allow} give
\begin{equation}\label{sweep}
\begin{split}
 V-8\ge{}&\min(A(x),A(y))-.000359\alpha-J_R(n)
        +\frac{\lambda}{k}(.13559-v_0(1-n))_+\\
 &+\alpha(n-t)
 \begin{cases}v_0& n\le t,\\
               C_y/(1-l)& n\ge t .
 \end{cases}
\end{split}
\end{equation}
Indeed \(P-tY=P-nY+(n-t)Y\). The coefficient of \(-Y\)
is negative below the fitted \(t\), so that side uses its upper
bound. The other side uses a lower bound fixed at \(l\).
On splitting at multiples of \(u\), at \(t\) and at
\(1-.13559/v_0\), the right side is concave on each piece.

\subsection{An overlap on the physical pole}\label{twolens}
For \(.043\le S\le.050,\ 2.45\le p\le2.455,\ R=1.30\)
we may add \(.00019\) to \eqref{sweep}. This is volume in the
25th cap already removed by the first 24. Use \(y=.050,k=.953\).
Every unit vector has inner projection at least \(t=.604\) on
some \(w_i\), since \(b_0-\gamma\sqrt{N_y}>.604\).
Otherwise this one vector with mark \((b_0-t)/\gamma\) would
contradict \eqref{allow}.

At the actual pole let \(X\) be the largest projection,
\(X\le r'=\kappa(2+y,2.455)<.621\). Move away from its maximizer
through slightly more than \(\arccos t-\arccos X\).
At the new point a different site supplies a projection at least
\(t\). Taking a limit with this index fixed and using the spherical
triangle inequality gives a second original projection at least
\(\cos(2\arccos t-\arccos X)\). Thus the sum is at least
\[
 J_*=2t\big(r't+\sqrt{(1-(r')^2)(1-t^2)}\big)
\]
by the cosine addition formula. Each exceeds \(.56\).

For a lower bound on the two lenses raise the pole height to
\(b=2.455/2\) and put \(H=1+y/2\),
\[
 a_\pm(v)=\big(vb\pm\sqrt{(U-v^2)(U-b^2)}\big)/U .
\]
These are the roots at onset in \eqref{lensder}. On \([1,H]\)
the upper root increases since \(H<b\), and the lower root is
increasing and convex. Hence the sum of the two lower roots is at
most \(a_-(1)+a_-(H)\). In the derivative formula the factor
\((a_+(v)-z)^2/(1-z^2)^{5/2}\) decreases from the lower root
through \(r'\) when the interval is active, since \(a_+(v)\le1\)
and \(z<2/3\). Integrate the remaining squared positive part and
use \(a^3+b'^3\ge(a+b')^3/4\) for nonnegative \(a,b'\).
The two lenses together have volume at least
\[
 \frac{\pi U^2(a_+(1)-r')^2}{48(1-(r')^2)^{5/2}}
       (J_*-a_-(1)-a_-(H))_+^3 .
\]
For their common triple use the actual heights. In \eqref{normbound}
below retain the pole height term and set
\(D=U-3/2-(2.45^2-4)/16\). A positive triple requires inner
cosine greater than \(.5-2D>.36\). On
\([.56,.621]^2\times[.36,c_0]\) the Gram determinant exceeds
\(.33\) by separate concavity and the eight corner tests. Thus
\eqref{fiberbound} bounds the triple by
\(32D^{7/2}/(105\cdot2.45\sqrt{.33})\).
The difference exceeds \(.00019772\) by \id{scalar/distant.py}.
We take the smaller credit once, irrespective of all later sites.

\subsection{The strips for the price calculation}
Here are all calls to \eqref{sweep}. In the first nine lines use
the clamped test. From \(.043\) require \(p\ge2.45\).
The column headed \(m-2\) specifies the multiplier of the current
upper endpoint \(y\) of \(S\).
\[
\begin{array}{cccl}
 S&k&m-2&\text{available rows}\\ \midrule
 {}[.018,.021]&1&y&\id{l17, rt08, rtlow, row32}\\
 {}[.021,.022]&1&y&\id{l17, rt08, row20, row32}\\
 {}[.022,.023]&1&y&\id{rinner, rt08, row20, row32}\\
 {}[.023,.026]&1&y&\id{rinner, row20, row32}\\
 {}[.026,.031]&1&y&\id{rinner, rowmid, rowhigh}\\
 {}[.031,.036]&.885&.55y&\id{tight16, bm, rowhigh}\\
 {}[.036,.039]&.899&.55y&\id{tight16, bm, bh}\\
 {}[.039,.041]&.909&.55y&\id{tight16, bh}\\
 {}[.041,.043]&.918&.55y&\id{tight16, bh}\\
 {}[.043,.049]&.948&.55y&\id{tight16, bx2}\\
 {}[.049,.050]&.953&.55y&\id{tight16}\\
 {}[.050,.059]&1&y&\id{tight16}
\end{array}
\]
Use steps of \(.0005\) in \(S\) through \(.049\), then \(.001\)
and \(.0045\), respectively. For the two lines from \(.043\)
through \(.050\) use \(p_0=2.45\) with the credit of
\proofref{twolens} through \(2.455\), then \(p_0=2.455\) with no
credit. On the last line use \(p_0=2.45\) without credit.
The program checks \(y\le a\) for each row, splits the price
interval at slot changes and bisects further until a single row
proves the bound on each subinterval, testing the breaks of
\eqref{sweep}. The minimum bounds exceed \(.00004976\) through
\(.031\), \(.00013494\) from \(.031\) through \(.043\), and
\(.00003268\) thereafter on the stated distance ranges.

\subsection{The side with a closer pole}
For \(.043\le S\le.059,\ p\le2.45\) we first exclude \(p\le p_0\)
using the following table.
\[
\begin{array}{ccc@{\qquad}ccc}
 S& k&p_0&S& k&p_0\\ \midrule
 {}[.043,.049]&.948&2.41188&[.053,.055]&.979&2.382\\
 {}[.049,.050]&.953&2.407&[.055,.057]&.989&2.373\\
 {}[.050,.051]&.959&2.402&[.057,.059]&1&2.363\\
 {}[.051,.053]&.969&2.392&&&
\end{array}
\]
Here \(y\) is the upper endpoint and we use just one auxiliary
direction. In the proof of \eqref{asin} use \(d'=p_0\) even when
\(p_0<2.4\), and check directly
\[
 b-s\ge (r'-s)/2,\qquad
 4(b-s)^2(1-(r')^2)>(r'-s)^2(1-s^2).
\]
Indeed \(0<s<b<r'<1\), so the first test gives
\(r'-b\le(r'-s)/2\). The second then gives
\[
 \arcsin b-\arcsin s\ \ge\ \frac{b-s}{\sqrt{1-s^2}}
 >\frac{r'-b}{\sqrt{1-(r')^2}}\ \ge\ \arcsin r'-\arcsin b .
\]
This proves \eqref{asin} on each of the seven lines. If \(p\le p_0\)
we can thus use mark \(\min(1,(b_0-b)/\gamma)\), whose square
exceeds \(N_y\) on each line. This contradicts \eqref{allow}.
There is no simultaneous rotation assumption for \(y>.050\).

On the remaining \([p_0,2.45]\) in each line use Lemma~\ref{polerow}
with the seven rows
\[
 \id{uhigh, s410, t450, n393, br418, s450, m370}.
\]
Split the \(p\) interval at every interior ceiling \id{hi} and the
\(S\) interval at every interior scale \id{delta} in this list.
On each of the resulting 41 closed rectangles take the largest
lower bound among the rows whose ceilings and scales cover the
upper endpoints. Use \proofref{slots} with \(q_0=2\) and tangent
at zero. The least lower bound exceeds \(.00017971\).
The tests are in \id{scalar/price.py}, \id{scalar/distant.py}
and \id{scalar/poles.py}.
This finishes Proposition~\ref{transition}.

\section{Exactly 24 sites below the shell}\label{shell}
Return to \(V\le8\). The case \(S=0\) is settled, and
Propositions~\ref{near} and \ref{transition} exclude
\(0<S\le.059\). We include the endpoint \(.059\) again in the
remaining estimates. Suppose \(S\ge.059\) and \(p\ge\sqrt6\).
First let \(.059\le S\le.123\), and put \(l=2.4494897<\sqrt6\).
Use Lemma~\ref{polerow} and \proofref{slots} with the tangent at
zero and the lower \(p\) endpoint in each line, with \(q_0=2\).
\[
\begin{array}{ccccc}
 \text{row}&R&S&p&\text{surplus}\\ \midrule
 \id{q66}&1.290&[.059,.066]&[l,2.478]&.00055280\\
 \id{p90}&1.280&[.066,.090]&[l,2.480]&.00114185\\
 \id{q73}&1.290&[.059,.073]&[2.478,2.500]&.00184448\\
 \id{j90}&1.281&[.059,.090]&[2.500,\infty]&.00035199\\
 \id{j90}&1.281&[.073,.090]&[2.480,\infty]&.00335607\\
 \id{i103}&1.274&[.090,.103]&[l,\infty]&.00276881\\
 \id{i123}&1.276&[.103,.123]&[l,\infty]&.00122045
\end{array}
\]
All upper \(S\) endpoints are the respective scales \(a\). The
first three lines use a pole at the upper \(p\) endpoint. The last
four require only the ordinary triples. Thus the unbounded ranges
really include the absence of a 25th site.

For \(S\ge.123\), count the first 24 distances through \(2.23\).
If the count is at most 21, take \(R=\sqrt6/2\) and subtract
21 caps at height one and three at \(2.23/2\). The surplus exceeds
\(.11184\) even at the slightly smaller radius used in the check,
\(\lfloor10^{24}\sqrt6\rfloor/(2\cdot10^{24})\).
Otherwise take \(R=1.26\) and choose \(c\) to be an upper bound on
\(C_R(\sqrt6/2)/W(\sqrt6)\) as in \id{scalar/screens.py}. The
checker uses the cap upper and weight lower bounds at the lower
bracket of \(\sqrt6\), giving \(c<.016099955\) and \(F_c\le0\)
beyond that bracket. Applying the \id{prefix} bound to \(L_0\)
and using \(1-W(2+t)\le3t/g\) in \eqref{signed} gives
\begin{equation}\label{pre}
 B_N(R)+\frac{N(N-1)}{20}\ell+(N-24)c+
     (\eta-3c/g)S_N-(24-N)\max(0,F_c(2.23))
\end{equation}
as a lower bound on surplus. Here the omitted inner sites, if any,
are beyond \(2.23\), and the other sites have already been covered
by the weight price. The coefficient of \(S_N\) is positive.
\[
\begin{array}{lccccc}
 \text{condition}&\text{row}&N&\Delta& S_N\text{ floor}&\text{surplus}\\ \midrule
 \text{count }22&\id{w22}&22&.23&0&.04673425\\
 \text{count }23&\id{w23}&23&.23&0&.00202620\\
 \text{count }24,\ d_{24}>2.16&\id{w24p}&24&.23&.16&.00146165\\
 d_{24}\le2.16&\id{u24p}&24&.16&.123&.00018711
\end{array}
\]
There is no further restriction on the three largest displacements.
This disposes of \(p\ge\sqrt6\).

\section{Two single-pole exclusions}\label{middle}
We are left with \(2.31<p<\sqrt6,\ q>2.406\).
Let \(.059\le S\le.1105\). Then
\(d_{24}\le2+S\le2.1105<2.11525\), so Lemma~\ref{windows}
applies to the first 25 sites whenever \(p\) is at most the
corresponding ceiling. It remains to cover the closed rectangles
\[
 \begin{array}{cc}
 p&S\\ \midrule
 {}[2.31,2.332]&[.084640,.1105]\\
 {}[2.332,2.35194]&[.073628,.1105]\\
 {}[2.35194,2.45]&[.059,.1105]
 \end{array}
\]
where we have enlarged the boundaries. Table~\ref{cuts} gives a
cover by 36 rectangles with 18 rows. In each use
Lemma~\ref{polerow} with \proofref{slots}, \(q_0=2.406\) and the
upper tangent to \eqref{budget} at the midpoint of the displayed
\(S\) interval. Every upper \(S\) endpoint is at most \(a\), and
every upper \(p\) endpoint is at most \(h\).

The rational tests in \id{scalar/poles.py} give a surplus above
\(.00001282\) on every line. For example \id{m370} has
\(a=.083,\ h=2.37,\ R=1.285\). On
\([2.35194,2.37]\times[.059,.065]\) the least computed bound
occurs at the lower endpoints. The corner itself is already
excluded by Lemma~\ref{windows}. The bound covers nearby points as
well. There are seven interior slot changes over the table.
For \id{v436} on \([2.418,2.436]\times[.064,.073]\), the critical
\(S\) lies between \(.06738770\) and \(.06738772\), and using only
the endpoints would overstate the lower bound by more than \(.00032\).

\begin{table}[htbp]
\centering\small
\caption{The middle range. Each line of each half is one closed
rectangle in \((p,S)\).}\label{cuts}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lcc@{\qquad}lcc@{}}
\toprule
Row&\(p\)&\(S\)&Row&\(p\)&\(S\)\\ \midrule
\id{r325}&\([2.31,2.325]\)&\([.08464,.1105]\)&\id{b409}&\([2.396,2.409]\)&\([.073628,.081]\)\\
\id{b342}&\([2.325,2.342]\)&\([.093,.1105]\)&\id{v414}&\([2.396,2.414]\)&\([.081,.091]\)\\
\id{a35}&\([2.325,2.35]\)&\([.08464,.093]\)&\id{br418}&\([2.4,2.418]\)&\([.059,.064]\)\\
\id{a35}&\([2.332,2.35]\)&\([.083,.08464]\)&\id{x425}&\([2.4,2.425]\)&\([.093,.1]\)\\
\id{m370}&\([2.332,2.37]\)&\([.073628,.083]\)&\id{tfar}&\([2.4,2.45]\)&\([.1,.1105]\)\\
\id{a35}&\([2.342,2.35]\)&\([.093,.1]\)&\id{br418}&\([2.409,2.418]\)&\([.065,.073]\)\\
\id{c375}&\([2.342,2.375]\)&\([.1,.1105]\)&\id{br418}&\([2.409,2.418]\)&\([.074,.079]\)\\
\id{x375}&\([2.35,2.375]\)&\([.083,.1]\)&\id{v436}&\([2.409,2.436]\)&\([.073,.074]\)\\
\id{m370}&\([2.35194,2.37]\)&\([.059,.065]\)&\id{n450}&\([2.409,2.45]\)&\([.079,.081]\)\\
\id{n393}&\([2.35194,2.393]\)&\([.065,.073628]\)&\id{x425}&\([2.414,2.425]\)&\([.081,.091]\)\\
\id{n393}&\([2.37,2.393]\)&\([.059,.065]\)&\id{tfar}&\([2.414,2.45]\)&\([.091,.093]\)\\
\id{v396}&\([2.37,2.396]\)&\([.073628,.083]\)&\id{v436}&\([2.418,2.436]\)&\([.064,.073]\)\\
\id{v396}&\([2.375,2.396]\)&\([.083,.091]\)&\id{s450}&\([2.418,2.45]\)&\([.059,.064]\)\\
\id{a40}&\([2.375,2.4]\)&\([.093,.1105]\)&\id{n450}&\([2.418,2.45]\)&\([.074,.079]\)\\
\id{v414}&\([2.375,2.414]\)&\([.091,.093]\)&\id{tfar}&\([2.425,2.45]\)&\([.081,.091]\)\\
\id{a40}&\([2.393,2.4]\)&\([.059,.064]\)&\id{tfar}&\([2.425,2.45]\)&\([.093,.1]\)\\
\id{b409}&\([2.393,2.409]\)&\([.065,.073628]\)&\id{s45}&\([2.436,2.45]\)&\([.064,.073]\)\\
\id{br418}&\([2.393,2.418]\)&\([.064,.065]\)&\id{n450}&\([2.436,2.45]\)&\([.073,.074]\)\\
\bottomrule
\end{tabular}
\end{table}

To check the union, \id{scalar/rectangles.py} takes all endpoints
on each axis and one representative of each intervening open interval.
Membership in each rectangle is constant on the resulting products.
Including the two closed exclusions gives 891 products over
\([2.31,2.45]\times[.059,.1105]\). All are covered.

\section{The remaining large displacements}\label{finish}
Finally suppose \(S\ge.1105,\ 2.31\le p\le2.45,\ q\ge2.406\)
and \(d_{24}\le2.33\). Use the last ten \id{wide} rows in
Lemma~\ref{boxrow}. All use \(N=24,\ R=1.275,\ c=.06952\).
Read one row per adjacent pair of endpoints, taking the right
endpoint as the pole ceiling \(h\).
\[
\begin{array}{ccc}
 d_{24}&p\text{ endpoints}&\text{rows in order}\\ \midrule
 {}[2,2.16]&2.31,2.33,2.35,2.38,2.41,2.45&
      \id{x33a,x35b,x38a,x41a,x45a}\\
 {}[2.16,2.33]&2.31,2.3235,2.34,2.3615,2.40,2.45&
      \id{t32a,t34a,t36a,t40b,t45a}
\end{array}
\]
In the first line \(\Delta=.16,\ \eta=.16,\ \lambda=0\), so
the last term in \eqref{boxres} is at least \(.16(.1105)\).
In the second line \(\Delta=.33,\ \eta=.167,\ \lambda=1.6\).
Every credit is nonnegative, so keep just the one at site 24
and use concavity on \([.16,.33]\).
All \(F_c\) beyond \(2.406\) are nonpositive. For each interval
\([l,h]\) the lower bound in \eqref{signed} is therefore at least
\[
 B_{24}(R)+27.6\ell+
 \eta\min\{z(1-\lambda z),\Delta(1-\lambda\Delta)\}
 -\max\{F_c(l),F_c(h)\},
\]
with \(z=.1105,.16\) in the two lines, respectively.
The results exceed \(.00037017\) and \(.00026146\).
In particular in \id{x45a} the maximum signed charge is less than
\(-.00037153428\). The pole is present in a bounded interval, so
Lemma~\ref{convexweight} allows this negative value. Replacing it by
zero here would leave a negative bound.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Assuming the certificate lemmas, Proposition~\ref{remaining} reduces
\(V\le8\) to the case with a finite \(S\). Proposition~\ref{transition}
and \S\S\ref{shell}--\ref{finish} exclude \(S\ge.018\).
Proposition~\ref{near} now forces \(S=0\) and a cell congruent
to \eqref{regular}. Conversely every cell congruent to that regular
24-cell of inradius one has volume \(8\).
\end{proof}

\section{Positive forms and their averages}\label{forms}
We prove Lemmas~\ref{boxrow}--\ref{distrow}. We first give the
pointwise tests and show how their averages imply the lemmas.
In \S\S\ref{capgeom}--\ref{simplexgeom} we give the substitutions
for the volumes. In \proofref{verify} we describe how the programs
prove the resulting signs over the entire domains.

\subsection{Normalizations}
For an ordinary triple \(T\) of \(N\) sites, a single-site function
\(L\), and an edge function \(A\), write
\begin{equation}\label{target}
 D_0(T)=\frac{10}3\left\{\frac{2}{N-1}\sum_{i\in T}L(\delta_i)
   +\sum_{\{i,j\}\subset T}(\cP_{ij}+A(x_{ij}))-(N-2)\cT_T\right\}.
\end{equation}
A bar on a triple function denotes the mean over unordered triples
of its type. Multiplication of \(\overline D_0\) by \(N(N-1)/20\)
gives \(I_N(L)+\sum A(x_{ij})\), since a given vertex and edge
occur with frequencies \(3/N\) and \(6/(N(N-1))\), respectively.

With \(N=24\), call an extra site the pole \(*\). Temporarily
move it out to its row ceiling \(h\) with direction unchanged.
Separation from the selected inner sites is preserved by
\eqref{kappa}. No comparison with later sites is used for this
move. With displacement scale \(a\), write \(u_i=\delta_i/a\)
for the marks in this section and give the pole mark zero. Then
\begin{equation}\label{polecap}
 x_{i*}\le h/4+e u_i,\qquad
 e=\id{e}\ge\frac{a}{2h}\left(1+\frac{4-h^2}{4+2a}\right)
\end{equation}
by \eqref{secant}. For a mixed triple \(j,k,*\) in a \id{pole}
row use
\begin{equation}\label{mixed}
 D_1(j,k,*)=10\left\{\frac{\cP_{j*}+\cP_{k*}}{23}
                         -\cT_{jk*}\right\}
\end{equation}
at this moved position. In a \id{wide} row with pole use \(D_1=0\).
The two means are over 2024 and 276 triples separately.
Since \(27.6(10/3)=92\) and \(27.6\cdot10=276\), each pole lens
in \eqref{mixed} is recovered once from its 23 occurrences, and
each mixed triple once. The pole cap at \(h/2\) is combined with
a loss at most \(C_R(p/2)-C_R(h/2)\) on restoring the original
position. This explains the start at index 25 in \eqref{poleres}.
When \(D_1=0\) the pole serves only to constrain angles.

\subsection{Kernels}
At pivot \(i\) with legs to \(j,k\), put \(X=x_{ij},Y'=x_{ik},Z=x_{jk}\).
Let \(H_0=1,\ H_1=Z-XY'\), and set
\[
 (n+1)H_{n+1}=(2n+1)(Z-XY')H_n
                   -n(1-X^2)(1-(Y')^2)H_{n-1}.
\]
This is the Legendre polynomial of degree \(n\) at the cosine
between the normalized perpendicular projections, times the product
of the projection lengths to power \(n\). It is a positive
semidefinite kernel by the spherical harmonic addition formula in
three dimensions. The polynomial recurrence covers zero projections.
Take
\[
 K_i(j,k)=\sum_n H_n\,v_{ij,n}\tr F_n v_{ik,n},
\]
using \(A_n\) in place of \(F_n\) at a pole pivot. The integer
matrices in \id{F}, \id{A} are divided by \(J\), starting at
\(n=0\). Positive semidefiniteness of each matrix gives positivity
of this kernel by the Schur product theorem. For \(j=k\) use
\(H_n=(1-X^2)^n\). In the ordinary test put
\[
 \Phi_0=\sum_{i\in T}
 \left\{\frac{N-2}3K_i(j,k)+
         \frac{K_i(j,j)+K_i(k,k)}6\right\}.
\]
Here \(j,k\) are the other two vertices. The sum over triples is
\((N-2)/6\) times the sum over pivots and ordered pairs of legs,
including repetitions. For mixed triples put
\[
 \Phi_1=\sum_{i\in T} K_i(j,k)
       +\frac1{46}\sum_{i\to j\ \mathrm{mixed}}K_i(j,j).
\]
The second sum includes both directions of the two mixed edges.
The two means together now restore the ordered sum on 25 sites
divided by 552. Each off-diagonal term accounting for both orders
has coefficient \(22/(3\cdot2024)=1/276\) or \(1/276\) directly.
A directed diagonal has coefficient \(22/(6\cdot2024)\) or
\(23/(46\cdot276)\), both \(1/552\).

In rows with \id{Q}, the matrices \(Q_n\) start at \(n=1\) and
are divided by \(J\). Use labels \(b_i=(1,u_i,0)\tr,\ b_*=(0,0,1)\tr\)
or \(b_i=(1,u_i)\tr\) for a two-column matrix. For each \(n\) let
\(G_{ij}=Z_n(x_{ij})b_i\tr Q_n b_j,\ D_i=b_i\tr Q_n b_i\).
Sum the following over all \(n\),
\[
 \Psi_0=\frac13\sum_{\{i,j\}\subset T}
      (G_{ij}+(D_i+D_j)/46),\qquad
 \Psi_1=\sum_{\{j,*\}\subset T}\left(G_{j*}/23+D_*/552\right).
\]
In the ordinary-only case the mean is the full ordered sum on 24
sites divided by 552. With a pole the two means give
\((\sum_{i,j}G_{ij}+D_*)/552\) per degree, since the pole diagonal
is included twice. The extra diagonal is nonnegative, and positivity
of the ordered sum follows from the addition formula on \(S^3\).

All leg blocks are lists of
\[
             C_r^b(x)=T_r\big((2x+1-b)/(1+b)\big)
\]
times a specified mark factor. At degree \(n\) a block of maximum
degree \(d\) uses \(0\le r\le d-n\), with exceptions for \(r=0\)
specified below. Negative upper limits give empty lists.

\subsection{Rows with independent intervals}
In the single-type \id{wide} and \id{prefix} rows the three
degrees are \id{degree}, the factors \(1,10\delta_j,10\delta_i\)
on leg \(ij\), and \(b=\id{basis\_cap}\).
There are no omissions. Take \(A=0\) in \eqref{target}. In
\id{wide} take \(L(t)=\id{v0}\,t-\id{v1}\,t^2\).
In \id{prefix} use
\[
 L(t)=.943368(t-.75t^2/.5876)-\eta t.
\]
The pointwise test is \(\ell+\Phi_0\le D_0\).
By \proofref{widegeom} the actual \(L_c(t)\) exceeds or equals
\(L(t)+\eta t(1-\lambda t)\). Averaging proves \eqref{boxres}
for these rows.

\subsection{The two types of triple}\label{transfers}
Use the following convention for all \id{pole} rows and for
\id{wide} rows with a pole. The latter use \(a=\Delta\).
Read the six entries of \id{degrees} as blocks numbered 0 to 5.
For \(n=0\) omit \(r=0\) in blocks 1, 3 and 5. Take \(b=\id{s}\)
on ordinary edges and \(b=\id{sp}\) on mixed edges. At an ordinary
pivot use blocks 0 through 3, with factors \((1,u_j,u_i,0)\)
to an ordinary neighbour and \((0,0,0,1)\) to the pole. At a pole
pivot use blocks 4 and 5 with factors \((1,u_j)\).

For both families let \(\ell_0,\ell_1\) be the first and second
entries of \id{free}, respectively, divided by \(J\). Read the
remaining entries divided by \(J\) in eight lists for
\(P_0,\ldots,P_7\) of degrees \id{marginals}, in the
basis \(C_r^b\). Use the ordinary coordinate for the first six
and the mixed coordinate for the last two. Start at \(r=1\)
in the first two lists and at \(r=0\) otherwise.
For \(b'=u_j+u_k,\ x=x_{jk}\), write
\[
 \begin{split}
 M_{jk}&=P_0(x)+b'P_1(x)+(u_j^2+u_k^2)P_2(x)+u_ju_kP_3(x),\\
 V_{jk}&=P_4(x)+b'P_5(x),\qquad
 W_j'=P_6(x_{j*})+u_jP_7(x_{j*}).
 \end{split}
\]
The pointwise tests for types \(f=0,1\) are
\begin{equation}\label{tworows}
 \ell_f+\Phi_f+\Psi_f+M_f'\le D_f ,
\end{equation}
where
\[
 \begin{split}
 M_0'&=\av_{i\in T}
  \left[-M_{jk}+\left(u_i-\frac{1-u_j-u_k}{22}\right)V_{jk}\right],\\
 M_1'&=M_{jk}+\left(u_k-\frac{1-u_j}{23}\right)W_j'
              +\left(u_j-\frac{1-u_k}{23}\right)W_k'.
 \end{split}
\]
The transfers \(M_{jk}\) cancel on taking the two means.
For \id{wide} the last four lists are empty. With the same \(L\)
and \(A=0\) as in the single-type \id{wide} test, and \(D_1=0\),
this proves the remaining assertion of Lemma~\ref{boxrow}.
In particular it uses no constraint on the sum of the marks.

In \id{pole} take \(L=L_0,\ A(x)=-\id{lam}\,(x-.5)_+\)
in \eqref{target}. The nonnegative term \(\id{lam}\,E\) recovered
in the volume bound may be dropped. For \id{j90}, \id{i103},
\id{i123}, \(\ell_1,M_{jk},W'_j\) vanish identically. Use just
the ordinary inequality and the inner restrictions of the matrices.
For the other rows use \eqref{mixed}.
Given an ordinary edge, the average mark of the third vertex in
an ordinary triple is \((s-u_j-u_k)/22\). Given a pole edge,
the other mark averages \((s-u_j)/23\). Thus
\[
 \overline D_0+\overline D_1\ge
 \ell_0+\ell_1+(s-1)\left(\overline V/22+2\overline W'/23\right),
\]
where the last means are over the 276 ordinary edges and 24 pole
edges, respectively, and absent terms are zero.

Since \(s\le1\), we need an upper bound for the parenthesis.
For \(i=0,1\) find \(d_i',f_i'\) such that
\[
 \begin{array}{ll}
 P_4+iP_5+\sum_{r\ge1}c_r(Z_r+1/23)\le d_i'
                      &\text{on }[-1,.5+a/4],\\
 P_6+iP_7\le f_i'&\text{on }[-1,h/4+e].
 \end{array}
\]
Use the first list in the matching \id{.sph} file divided by
\(10^{10}\) for the nonnegative \(c_r\), the same at both
endpoints. Take \(f_i'=0\) for an absent pole.
Interpolate in \(u_j+u_k\) and \(u_j\) respectively, both in
\([0,1]\). Their means are \(s/12,s/24\), and the added zonal
sum has nonnegative mean. This gives the required bound
\begin{equation}\label{supports}
 v+zs=\frac{d_0'+(d_1'-d_0')s/12}{22}
        +\frac{2(f_0'+(f_1'-f_0')s/24)}{23}.
\end{equation}
For \(z>0\) replace the convex quadratic \((s-1)(v+zs)\) by its
lower tangent at one. Together with \eqref{basic} applied at the
moved position and the restoration of the pole this gives
Lemma~\ref{polerow}.

\subsection{Rows with the two edge polynomials}
The \id{distant} files have \(N=24\) and just ordinary triples,
with \(u_i=\delta_i/a\). Use the three blocks from \id{degree}
with factors \(1,u_j,u_i\), \(b=\id{basis\_cap}=.52\), omitting
\(r=0\) in the second block at \(n=0\).
In \eqref{target} use \(L=L_0\) and
\[
 A(x)=\alpha(R_e(x)-tV_e(x))-\lambda(x-.5)_+.
\]
The test on a triple of mark sum \(w\) is
\begin{equation}\label{dtest}
\begin{split}
 \frac{L+V'w}J+\Phi_0+\Psi_0
 &+\av_{i\in T}\left(u_i-\frac{1-u_j-u_k}{22}\right)
           \frac{m_0+m_1(u_j+u_k)}J\\
 &\le D_0(T)+\frac{10}3\sigma\alpha(e_3-\cW(T)).
\end{split}
\end{equation}
Here the average applies to the whole product, and \(L\) in the
numerator is the integer in Lemma~\ref{distrow}. The mean of \(w\)
is \(s/8\). The last term on the left has mean
\((s-1)(m_0+m_1s/12)/(22J)\) as in \proofref{transfers}.
The coefficient of the sum of pure remainders after averaging and
multiplying by \(27.6\) is \(27.6(10/3)/2024=1/22\), apart from
\(\sigma\alpha\). Bonferroni on these 24 cuts gives \eqref{dres}.

\section{Geometry of caps}\label{capgeom}
We derive bounds for the volumes in the pointwise tests. The
elementary formulas here also justify the derivatives used in
\proofref{small}. For these formulas write \(h_i=d_i/2\), including
a pole at its moved height if one is used.

\subsection{Singles and pairs}
Differentiation of \(L_0\) at \(t\), \(h=1+t/2<R\), gives
\(L_0'(t)=(2\pi/3)(U-h^2)^{3/2}\). In the certificate ranges
\(U<2\). For \(0\le t\le\Delta\) or \(0\le t\le a\), as appropriate,
\begin{equation}\label{singles}
 L_0(t)\ge l_0 t\left(1-\frac{3t}{4(U-1)}\right),\qquad
                  0<l_0\le(2\pi/3)(U-1)^{3/2}.
\end{equation}
Apply \((1-z)^{3/2}\ge1-3z/2+3z^2/8\) with
\(z=(t+t^2/4)/(U-1)<1\) to the derivative. The terms of degree
at least two in \(t\) have nonnegative sum since \(U-1<1\).
Integrating proves \eqref{singles} (the parenthesis is positive
in use).

For two caps of heights \(h,k\) and cosine \(x\) write
\(\cP(x,h,k)\) for their lens volume. On the ranges used below
\(h>xk,\ k>xh\), so both planes bind at the nearest point of
the intersection of their outer halfspaces. We have
\begin{equation}\label{lensder}
 \cP_x=\frac{\pi(U-\rho^2)_+^2}{4\sqrt{1-x^2}},\qquad
 \rho^2=\frac{(h+k)^2}{2(1+x)}+\frac{(h-k)^2}{2(1-x)}.
\end{equation}
Indeed in the plane of the normals integrate along a ray, including
the perpendicular disk area. A threshold \(h\sec\theta\) gives
\(\pi(U-h^2\sec^2\theta)_+^2/4\) per unit angle. At the ray where
the two thresholds agree the two angles sum to \(\arccos x\)
and the common squared radius is \(\rho^2\).
Differentiating the two angular integrals at this boundary gives
\eqref{lensder}. For an active ray a primitive with \(v=\tan\theta\)
is
\[
 \frac{\pi}4\left(U^2\arctan v+(h^4-2Uh^2)v+h^4v^3/3\right).
\]
The lens vanishes for \(x\le2/U-1\) since \(h,k\ge1\).
Thereafter \(\rho^2\) decreases as long as both planes bind, giving
convexity of the lens in \(x\). Limits at antipodal directions
are taken from the zero region.

\subsection{Triple volumes}
For three unit normals let \(G\) be their Gram matrix,
\(x=x_{12},y=x_{13},z=x_{23},\ g_T=\det G\), and let
\(\mathbf h=(h_1,h_2,h_3)\tr\). A point \(v\) of the triple has
projections \(\mathbf h+\mathbf t\), \(\mathbf t\ge0\).
For separated sites the inequality
\(|v-\sum_i h_i w_i/2|^2\ge0\) expands to
\begin{equation}\label{normbound}
 |v|^2\ge\frac32+\frac14\sum_i(h_i^2-1)
   +\frac12\sum_{i<j} h_i h_j(\kappa(2h_i,2h_j)-x_{ij})
   +\mathbf h\tr\mathbf t .
\end{equation}
In particular, putting \(s_0=\sum_{i<j}|x_{ij}-.5|\), we have
\(|v|^2\ge3/2+s_0/2+\sum_i t_i\) on our ranges.
Indeed the first sum before its factor is at least
\(\sum\delta_i\ge2\sum(x_{ij}-.5)_+\). The second uses
\(\kappa(2h_i,2h_j)\ge.5\).

For \(g_T>0\), projections \(\mathbf p\) in the three directions
have volume density
\[
 \frac2{\sqrt{g_T}}\big(U-\mathbf p\tr G^{-1}\mathbf p\big)_+^{1/2},
\]
by integration along the remaining line. In particular if
the expression inside the positive part at
\(\mathbf p=\mathbf h+\mathbf t\) is at most
\(D-\mathbf h\tr\mathbf t\), then
\begin{equation}\label{fiberbound}
 \cT\le \frac{16 D_+^{7/2}}{105\sqrt{g_T}\prod h_i}.
\end{equation}
Use \(r=\mathbf h\tr\mathbf t\) with slice factor
\(r^2/(2\prod h_i)\) and
\(\int_0^1r^2\sqrt{1-r}\dd r=16/105\).
In using \eqref{normbound} for this purpose take the minimum-norm
point with the prescribed projections.

For the derivative in \(x\) at fixed heights put
\[
 \begin{aligned}
 m&=1-x^2,&
 (\mu_1,\mu_2)&=\frac1m(h_1-xh_2,h_2-xh_1),\\
 r^2&=U-h_1\mu_1-h_2\mu_2,&
 l&=\frac{h_3-y\mu_1-z\mu_2}{\sqrt{g_T/m}} .
 \end{aligned}
\]
Then
\begin{equation}\label{trider}
          \cT_x=\frac{2}{3\sqrt m}
                 \int_l^\infty (r^2-v^2)_+^{3/2}\dd v.
\end{equation}
In fact with \(D=U-\mathbf p\tr G^{-1}\mathbf p\) differentiation
gives
\[
 \partial_x\left(2D_+^{1/2}/\sqrt{g_T}\right)
 =\partial_{p_1}\partial_{p_2}
                  \left(2D_+^{3/2}/(3\sqrt{g_T})\right).
\]
This holds also weakly across the boundary, since the first
derivatives on the right vanish there and the remaining inverse
square root is locally integrable. Integrating on the three
half-lines and completing the square in \(p_3\) proves the formula,
with a continuous right side for positive definite \(G\).

\section{Independent displacement intervals}\label{widegeom}
We specify the geometric substitutes for Lemma~\ref{boxrow}.
The \id{prefix} single-site estimate is \eqref{singles} with
\(l_0=.943368\). For \id{wide} we require
\begin{equation}\label{gain}
 L_c(t)\ge v_0t-v_1t^2+\eta t(1-\lambda t)
                 \quad(0\le t\le\Delta),
\end{equation}
using \id{v0}, \id{v1}. Put \(f(t)=L_c(t)/t\), extended by
\(L_c'(0)\). With \(h=1+t/2\),
\[
 L_c'(t)=\frac{2\pi}3(U-h^2)^{3/2}-\frac{3c}g(1-t/g)^2,\qquad
 L_c'''(t)=\frac{\pi(2h^2-U)}{2\sqrt{U-h^2}}-\frac{6c}{g^3}.
\]
Here \(g=\sqrt8-2\). In the four 28-site rows both terms in
the last difference are between zero and nine.
Since \(f''(t)=\int_0^1 u^2 L_c'''(ut)\dd u\), we have
\(|f''|\le3\). On dyadic subintervals of length \(l\),
\id{count28.py} checks that \(f(t)-v_0+v_1t\) at both ends
exceeds \(3l^2/8\), the linear interpolation error bound.
It also checks \(v_0>v_1\Delta>0\).

For the remaining 15 rows \(L_c'''\) is increasing, so \(f''\)
is increasing. With \(t_0=\id{t0}>0\), the difference of \(f\)
from its tangent at \(t_0\), divided by \((t-t_0)^2\), is
\[
 \int_0^1(1-u)f''(t_0+u(t-t_0))\dd u .
\]
It is smallest at zero. In \id{higher.py} the checks are
\[
 f(0)\ge A=2f(t_0)-L_c'(t_0),\quad
 v_0+\eta\le A,\qquad
 v_1+\eta\lambda\ge(f(t_0)-L_c'(t_0))/t_0 .
\]
Thus the tangent yields \eqref{gain} even when \(f''\) changes sign.

\subsection{Lens supports}
For excesses \(a',b'\in[0,\Delta]\) use
\(\beta=\id{rate}/1000\). The checker verifies
\(\beta\le(6+2\Delta)/(4(2+\Delta)^2)\) and
\(\beta\Delta<1/4\). The product coefficient in \eqref{kappa}
decreases in both arguments, so
\[
 x\le .5+(a'+b')/4-\beta a'b'\le x_*:=.5+\Delta/2-\beta\Delta^2 .
\]
Take \(H=\id{H}\) in \id{wide} and \(H=4\) in \id{prefix}.
In all cases \(H\ge(1+x_*)/(1-x_*)\) and
\(x_*(1+\Delta/2)<1\). Put
\[
 \begin{split}
 B&=2/U-1+(a'+b')/U+
          \big((a'+b')^2+H(a'-b')^2\big)/(8U),\\
 w&=x-B,\qquad J'=A_0+A_1(x-w/4).
 \end{split}
\]
For the \id{wide} rows containing the field \id{R}, use
\(k=\id{k},\ A_0=\id{a},\ A_1=\id{b},\ \nu=.03375\).
For all other rows here use
\((k,A_0,A_1,\nu)=(.659858,1.1115,.5754,0)\).
For \(x\ge0\) we claim
\begin{equation}\label{widelens}
 \cP\ge k\left(w_+^3/(J')^2+\nu w_+^5\right).
\end{equation}
If \(w>0\), integrate \eqref{lensder} from \(B\) to \(x\).
For \(B\le y\le x\), \(U-\rho^2(y)\ge U(y-B)/(1+y)\).
The resulting lower integral is \(\pi U^2w^3/12\) times the
expectation of
\(f(y)=(1+y)^{-5/2}(1-y)^{-1/2}\) with density
\(3(y-B)^2/w^3\). Its argument has mean \(x-w/4\) and variance
\(3w^2/80\). For \(0\le y\le.7\),
\[
 f''(y)=\frac{12y^2-16y+7}{(1-y^2)^{5/2}(1+y)^2}\ge1.8 .
\]
For the strengthened rows this is checked by squaring and testing
Bernstein coefficients on tenths. Thus the expectation exceeds or
equals the value at the mean plus \(.9\) times the variance.
For \(\nu=0\) Jensen alone suffices. The function \(1/\sqrt f\)
is concave on the interval. Its tangent at \id{anchor} (default
\(.44\)) is bounded above by \(A_0+A_1 y\) by separate comparisons
of intercept and slope. Using \(k\le\pi U^2/12\) proves
\eqref{widelens}. For \(w\le0\) use \(J'>0\).
Supporting the two positive-part powers at \(t,z\ge0\) gives
\[
 \cP\ge k\{3t^2 w-2t^3J'+\nu(5z^4w-4z^5)\}.
\]
The table uses \(t=j/2048,\ 0\le j\le512,\ z=1.36t\).
The zero lower bound is used for any interval reaching negative
cosines.

\subsection{Triple costs}
Let \(\tau=U-3/2\). In \id{prefix}, \eqref{normbound} and
\eqref{fiberbound} give the upper bound
\[
 .261\left[.0876-\tfrac12\sum(.5-x_{ij})_+\right]_+^{7/2}.
\]
Positive volume forces all cosines into \([.3248,x_*]\).
Separate concavity of \(g_T\) permits checking the determinant and
the coefficient at the eight corners. For \id{wide} instead use
\(s_0=\sum|x_{ij}-.5|\). We may assume \(s_0<2\tau\le.34\).
On this octahedron
\[
              g_T\ge g(s_0)=.5-s_0/2-s_0^2>0 .
\]
Indeed its six vertices with one entry \(.5\pm s_0\) and the
others \(.5\) are positive definite and obey this bound.
Use convexity of the positive definite cone and concavity of
\(\log\det\). Thus possible singularities have zero volume.
For \id{wide} files without \id{R} the bound is
\(\id{tc}\,[\tau-s_0/2]_+^{7/2}\), with
\(\id{tc}\ge16/(105\sqrt{g(2\tau)})\) checked directly.

For the remaining rows we improve the integral in \eqref{fiberbound}.
Let \(G_0\) have all three cosines \(.5\),
\(r=\sum t_i,\ \mathbf p_0=\mathbf1+\mathbf t\) and
\(\ell=G_0^{-1}\mathbf p_0=(1-r)\mathbf1/2+2\mathbf t\).
Restrict first to \(r\le\tau-s_0/2\), by \eqref{normbound}.
The quadratic inequality with comparison vector \(\ell\) gives
\[
 \begin{split}
 \mathbf p\tr G^{-1}\mathbf p
 &\ge 2\ell\tr\mathbf p-\ell\tr G\ell\\
 &=\mathbf p_0\tr G_0^{-1}\mathbf p_0
       +\sum_i\delta_i\ell_i-2\sum_{i<j}\ell_i\ell_j(x_{ij}-.5).
 \end{split}
\]
By \eqref{kappa} the last two terms have sum at least
\[
 \begin{split}
 &\sum_i\delta_i\ell_i(1-(\ell_j+\ell_k)/2)
                  +2\sum_{i<j}\ell_i\ell_j(.5-x_{ij})_+\\
 &\quad\ge(1-r)^2\left(\tfrac14\sum_i\delta_i+
                             \tfrac12\sum_{i<j}(.5-x_{ij})_+\right)
 \ge (1-\tau+s_0/2)^2s_0/2 ,
 \end{split}
\]
since \(\ell_j+\ell_k\le1+r\) for the complementary indices.
Put \(D=\tau-(1-\tau+s_0/2)^2s_0/2\).
Writing \(\mathbf t=r v\), with \(v\) uniform on the simplex
\(\sum v_i=1,\ v_i\ge0\), gives
\(\mathbf p_0\tr G_0^{-1}\mathbf p_0=3/2+r+qr^2\),
\(q=2\sum v_i^2-.5\). Extending the radial integral,
\[
 \cT\le\frac1{\sqrt{g(s_0)}}\,\E_v
                   \int_0^\infty r^2\sqrt{(D-r-qr^2)_+}\dd r .
\]
The coordinate area \(1/2\) of the simplex cancels the factor two
in the density. Under \(Dz=r+qr^2\) the integral becomes
\[
 D^{7/2}\int_0^1 z^2\sqrt{1-z}\,
    \frac4{\sqrt{1+y}(1+\sqrt{1+y})^2}\dd z,\qquad y=4qDz .
\]
The fraction is at most \(1-y+15y^2/16\). With
\(b=\sqrt{1+y}-1\), multiplying the difference by
\(16(1+b)(2+b)^2\) gives
\(b^3(448+728b+464b^2+135b^3+15b^4)\ge0\).
The simplex formula
\(\E\prod v_i^{j_i}=2\prod j_i!/(2+\sum j_i)!\) gives
\(\E q=1/2,\ \E q^2=19/60\).
The normalized \(z\)-weight has moments \(2/3,16/33\).
Since \(15(19/60)(16/33)<2.304\), the upper bound used is
\begin{equation}\label{triplehigher}
 \cT\le\frac{16D^{7/2}}{105\sqrt{g(s_0)}}
                    (1-4D/3+2.304D^2).
\end{equation}
It decreases in \(s_0\). The logarithmic derivative of the
numerator including the parenthesis in \(D\) is at least \(3/D\)
for \(0<D\le.17\), \(D'\le-(1-.17)^2/2\), and
\((.5+2s_0)/(2g(s_0))<2.8\).
The table rounds a lower bound on \(s_0\) down in units of
\(1/50000\) and decreases the determinant bound to its value at
the next grid point capped at \(2\tau\). At and beyond \(2\tau\)
the cost is zero.

\section{Displacements on a simplex}\label{simplexgeom}
For Lemmas~\ref{polerow} and \ref{distrow} we have \(S\le a\).
Thus the local marks are nonnegative with sum at most one.
Use the larger angular domain consisting of the Gram condition,
\(x_{jk}\le.5+a(u_j+u_k)/4\) on ordinary pairs, and
\eqref{polecap} on pole edges. For the single gains use
\eqref{singles}. The constant \(l_0\) is the field \id{l0} in
\id{pole}, \(1.20026\) for \id{tight16}, and
\((2\pi/3)(U-1)^{3/2}\) rounded down to \(10^{-6}\) otherwise.

\subsection{Interpolation in the heights}
Put \(H=1+a/2\). For an ordinary lens take \(k=1\) and let \(b\)
be the sum of the two marks. At a fixed sum of heights the lens is
smallest when all the excess is on one side. Indeed this maximizes
\(\rho^2\) in \eqref{lensder} and we may integrate from the zero
region. For a mixed lens take \(k=h/2\) with \(h\) the pole ceiling,
and \(b\) the ordinary mark. In both cases a lower bound is
\begin{equation}\label{chord}
 (1-b)\cP(x,1,k)+b\cP(x,H,k)-\frac{a^2}8 b(1-b)D(x).
\end{equation}
Here \(D\) dominates the second height derivative on \([1,H]\).
For a variable first height \(v\), put
\(r=\sqrt{U-v^2},\ z=(k-xv)/\sqrt{1-x^2}\).
The derivative is minus the section volume
\(\pi(r-z)_+^2(2r+z)/3\), so
\[
 \cP_{vv}=\pi(r-z)_+
                \left(2v-\frac{x(r+z)}{\sqrt{1-x^2}}\right).
\]
Subtracting \(D(x)v^2/2\) before taking the chord gives
\eqref{chord}. The following choices are verified by interval
subdivision in \id{geometry.py} or the respective \id{scalar.py}.
\[
\begin{array}{ll}
 \text{lens}&D(x)\\ \midrule
 \id{pole},\ \text{ordinary}&\min(1.2,5(x-\id{cut})_+)\\
 \id{pole},\ \text{mixed}&\id{cm}\\
 \id{tight16}&\min(1,4.02(x-.18)_+)\\
 \text{other }\id{distant}&\min(1.35,5(x-D_0)_+)
\end{array}
\]
Here \(D_0\) is \(2/U-1\) rounded down to \(.001\).
On the active range \(r-z\) decreases with \(v\) and increases
with \(x\), while \(r+z\) decreases with both. The checks use
\(1/\sqrt{U-1}>x/\sqrt{1-x^2}\) and \(v>xk,\ k>xv\).
For a box \(l\le x\le u,\ v_0\le v\le v_1\) in the check,
with \(l\ge0\), an upper bound to compare with \(D(l)\) is
\[
 \pi\big((r-z)(u,v_0)\big)_+
 \left(2v_1-\frac{l}{\sqrt{1-l^2}}(r+z)(u,v_1)\right)_+ .
\]

For an ordinary triple let \(\cT_0\) use unit heights and
\(\cT_i\) raise just height \(i\) to \(H\). With \(w=\sum u_i\)
on the triple, use
\begin{equation}\label{tripchord}
 \cT\le(1-w)\cT_0+\sum_i u_i\cT_i+\mu\sum_{i<j}u_i u_j .
\end{equation}
Here \(\mu\) is \id{mix} for \id{pole}, \(.00018\) for
\id{tight16}, and \(10^{-7}\id{mix}\) for the other
\id{distant} rows. Varying one height gives a convex function.
Indeed the section radius decreases, and the normalized cutoffs
on the section increase since \(h_i h_j>Ux_{ij}\).
Thus the derivative, minus the section volume, increases.
Telescope the height increments. The increment in coordinate \(i\)
starting at unit heights is at most \(u_i(\cT_i-\cT_0)\).
To compare to the increment after previous coordinates have been
raised, integrate the mixed derivatives once for each pair.

For these derivative estimates take \(c=.5+a/4\) in \id{pole}
and round this ceiling up to a multiple of \(.001\) in \id{distant}.
Thus \id{tight16} uses \(c=.515\) here, while its angular
subdivision keeps the ceiling \(.51475\).
When \(U(3+2(x+y+z))\le9\), all the triple volumes vanish by
Cauchy's inequality on the sum of the normals. Otherwise the
cosines are positive, as verified below. Fix the first two
projections as in \eqref{trider}. The mixed height derivative is
the area of a disk segment in radius \(r\) at offset \(l\), divided
by \(\sqrt{1-x^2}\), or zero for an empty slice. In particular
\(r^2\le U-2/(1+x)\), and
\[
 l\ge f(x)=\frac{1-2cH/(1+x)}{\sqrt{1-2c^2/(1+x)}} .
\]
For if \(y<xz\) or \(z<xy\), then \(y\mu_1+z\mu_2\le cH\),
and \(1-cH>f(c)\ge f(x)\). Otherwise the coefficients of
\(h_1,h_2\) in this expression are nonnegative. Raise both to
\(H\), drop the term \(-(y-z)^2/(2(1-x))\) from the squared
denominator of \(l\), and increase \((y+z)/2\) to \(c\), which
decreases the quotient. The numerator stays positive by
\(1+(2/U-1)>2cH\). These scalar comparisons hold also for
\(c=.515,\ H=1.0295\) in \id{tight16}.

The chord length at offset \(v\ge f(x)\) is at most
\(2\sqrt{2r(r-v)}\). Thus for \(x>2/U-1\) it suffices to check
\[
 \frac{(a/2)^2}{\sqrt{1-x^2}}\,\frac43\sqrt{2r}\,
                          (r-f(x))_+^{3/2}\le\mu .
\]
The programs use intervals of width \(.001\), taking upper
bounds on \(r\) and \(1/\sqrt{1-x^2}\) at the right endpoint and
bounding the numerator of \(f\) below at the left and its
denominator above at the right. This proves \eqref{tripchord}.

\subsection{Separate convexity in the cosines}
We must evaluate \(\cT_0,\cT_i\) only at box corners. To justify
this, set each of these functions to zero when
\[
              U(3+2(x+y+z))\le(\textstyle\sum h_i)^2 .
\]
This also defines the extension at non-Gram corners. The complementary
region lies inside
\[
 (c-x)+(c-y)+(c-z)\le\sigma,\qquad
             \sigma=3c-(9/U-3)/2
\]
using the exact value of \(\sigma\) in \id{pole}. In
\id{distant} round \(\sigma\) up to the next multiple of \(.001\),
except that \id{tight16} uses the larger bound \(.386\) with
\(c=.515\). In the checks \(0<\sigma<c\) and
\(g_T\ge1-3c^2>0\) throughout this simplex.

Put \(A=G^{-1},\ B=\operatorname{adj}(G)\mathbf h,\ 
\nu=B/g_T,\ d=U-\mathbf h\tr\nu\).
The files \id{convex.py} check \(B_i>0\) and
\begin{equation}\label{convexsign}
 5B_1B_2 B_3^2(1-x^2)
       -(g_T d)(h_1-xh_2)(h_2-xh_1)g_T^2>0
\end{equation}
for \((1,1,1),(H,1,1),(1,1,H)\), sufficient by symmetry.
They substitute \((x,y,z)=c\mathbf1-\sigma v\), homogenize in
\(v_1,v_2,v_3,1-\sum v_i\) and verify positive coefficients.
Since \(\nu>0\), the nearest point has projections \(\mathbf h\).
The volume is zero for \(d\le0\). Otherwise in \eqref{trider}
\[
 l=B_3/\sqrt{(1-x^2)g_T}>0,\quad d=r^2-l^2,\quad
 d_x=2\nu_1\nu_2,\quad (r^2)_x=2\mu_1\mu_2.
\]
Substitute \(v^2=r^2-dt\) in that integral. The integrand after
substitution is proportional to
\(d^{5/2}t^{3/2}/\sqrt{r^2-dt}\). Thus the logarithmic derivative
of \(\cT_x\) is at least
\((5d_x/d-(r^2)_x/l^2)/2\), positive by \eqref{convexsign}.
The derivative starts at zero at onset. At the Cauchy cutoff
\(d\le0\), by applying Cauchy's inequality at the prescribed
projections. This proves separate convexity of the extension,
hence the upper bound by trilinear interpolation from eight corners.

\subsection{Integrating at a corner}
At an active corner set \(p_i=h_i+t v_i/\nu_i\), \(v_i\ge0\),
\(\sum v_i=1\), and \(q(v)=\sum A_{ij}v_i v_j/(\nu_i\nu_j)\).
Set \(d\,z'=2t+q(v)t^2\) and
\(f(y)=1/(\sqrt{1+y}(1+\sqrt{1+y})^2)\). The projection integral gives
\begin{equation}\label{intcost}
 \cT=\frac{d^{7/2}}{\sqrt{g_T}\prod\nu_i}
 \int_{\triangle}\int_0^1 (z')^2\sqrt{1-z'}\,
          f(dq(v)z')\dd z'\dd v_1\dd v_2 .
\end{equation}
Indeed the Jacobian in \(t,v_1,v_2\) is \(t^2/\prod\nu_i\)
and the remaining squared radius is \(d-2t-q(v)t^2\).

For \id{pole} and \id{tight16} take \((B_0,N)=(16/9,21)\),
and for the other \id{distant} files take \((33/16,25)\).
At each call the verifier checks
\[
           0\le b_{ij}=1-\frac{d A_{ij}}{B_0\nu_i\nu_j}\le2 .
\]
Therefore \(0\le v\tr b v\le1\) since \(q(v)\ge0\).
Expand \(f(B_0(1-u))\) about zero through order \(N\), with
\(u=1-z'+z'v\tr b v\). The coefficients are nonnegative.
Indeed the radical is \(\sqrt{1+B_0}\sqrt{1-B_0 u/(1+B_0)}\),
with rational first factor \(5/3\) or \(7/4\). Its reciprocal and
the reciprocal of one plus this radical have nonnegative series
converging through \(u=1\), by the binomial and geometric series.
Add the tail at one, \(1/4\) minus the partial sum, to the
constant. This bounds the series above on the whole interval.

For each resulting coefficient \(f_i\) the weight on the uniform
simplex mean of \((v\tr b v)^k,\ 0\le k\le i\), is
\[
          \tfrac12 f_i\binom ik
                   \operatorname{Beta}(k+3,i-k+3/2).
\]
The factor \(1/2\) is the coordinate area. In \id{integrate}
the degree \(m=2k\) Bernstein coefficient at \(\alpha\) is obtained
by summing over ordered \(i,j\) the preceding coefficient at
\(\alpha-e_i-e_j\) times
\(b_{ij}\alpha_i(\alpha_j-\mathbf1_{i=j})/(m(m-1))\).
Omit invalid indices. This follows by multiplying Bernstein
monomials. Their integrals at a given degree are equal, so
the mean of the coefficients gives the uniform mean.
All entries are nonnegative and rounded up.

\subsection{Mixed triples}
In \id{pole} let \(l=\id{lo}\le h\), with \(x,y\) the two mixed
cosines and \(z\) the ordinary cosine. Put
\[
 D_0=U-3/2-(l^2-4)/16,\quad
 D=D_0-\tfrac12\big((l/4-x)_++(l/4-y)_++(.5-z)_+\big).
\]
Apply \eqref{normbound} at the moved pole height \(h/2\).
Monotonicity of \(\kappa\) justifies the weaker parameter \(l\)
in both deductions. If \(D>0\) the cosines belong to
\[
 {}[l/4-2D_0,h/4+e]^2\times[.5-2D_0,.5+a/4].
\]
The eight corners give a positive determinant lower bound \(g_0\)
by separate concavity. Equation~\eqref{fiberbound} now gives
\[
 \cT_{jk*}\le\frac{16}{105\sqrt{g_0}}\frac2l D_+^{7/2}
             \le\id{tc}\,D_+^{7/2}.
\]
In the relaxed test the expression on the right is simply a
function of the angles. Its geometric validity is needed only at
realized triples. In particular no step has required \(p\ge l\).
The table takes upper endpoints of the cosines and rounds \(D_+\)
up to a multiple of \(10^{-5}\).

\section{Verification of the inequalities}\label{verify}
Each of the 62 volume files specifies rational coefficients. We
describe the checks on these numbers. A file with two triple types
requires two separate domain checks, making 96 in all. In the table
\(K\) is the denominator for rounding up coefficients, distinct
from the input scale \(J\).
\[
\begin{array}{lrrc}
 \text{directory or group}&\text{files}&\text{domains}&K\\ \midrule
 \id{wide}&19&29&2^{32}\\
 \id{prefix}&4&4&2^{32}\\
 \id{pole}&27&51&2^{33}\\
 \id{distant},\ \id{tight16}&1&1&2^{36}\\
 \id{distant},\ \text{other}&11&11&2^{32}\ (2^{29}\text{ at degree }17)
\end{array}
\]
The 27 files of zonal coefficients in \id{pole} enter only the
one-variable bounds \eqref{supports}.

\subsection{Polynomial arithmetic}
Python constructs the forms over the rationals. Positive definiteness
of each required matrix follows by eliminating successive positive
diagonal pivots, subtracting the outer product of the pivot column
divided by the pivot from the remaining block. Move the right side
of each pointwise inequality to the left. For each of the ten
monomials
\[
              1,\quad u_i,\quad u_i^2,\quad u_j u_k\quad(j<k)
\]
collect the angular polynomials in the difference, retaining separate
arrays when useful. Here the variables are \(10\delta_i\) in the
independent-interval calculation, with the corresponding rescaling
of any normalized marks in the forms. It suffices to bound each
coefficient above since all marks are nonnegative. The volume
terms that need local estimates are dealt with below.

For example on \(x=-1+Lz,\ 0\le z\le1\), the degree \(n\)
Bernstein coefficient of \(x^p\), \(p\le n\), at index \(r\) is
\[
       \sum_{i=0}^{\min(p,r)}
       \binom pi(-1)^{p-i}L^i\binom ri\big/\binom ni .
\]
Apply this in the three coordinates and round each result up
in units of \(1/K\). Bisect by the midpoint de Casteljau algorithm,
rounding averages up. This preserves upper bounds since the basis
functions and the subdivision weights are nonnegative.

For an array \(p_\alpha\) of degrees \(n_i\) on a subbox, choose
any slopes \(q_i\). An affine upper bound in local coordinates
\(z_i\in[0,1]\) is
\[
             \max_\alpha(p_\alpha-\alpha\cdot q)
                        +\sum_i n_i q_i z_i .
\]
Indeed the mean Bernstein index in coordinate \(i\) is \(n_i z_i\).
The equivalent formula with centred coordinates uses the same
identity. When rounding a slope on \([-1,1]\) we allow a unit in
the constant for its error.

Write \(G\) for the Gram matrix of the three directions. The
constraint \(v\tr Gv\ge0\) for any fixed integer vector \(v\)
is affine in the cosines. In particular a strictly negative upper
bound at all eight corners discards the box. A nonnegative
multiple of this affine function may also be added to a proposed
upper bound. We can permute the ordinary vertices, carrying each
opposite mark with its cosine. For a mixed triple only the two
ordinary vertices can be exchanged. Thus after full levels of
angular bisection we can restrict to boxes with ordered indices
in the interchangeable coordinates. Equal indices are retained.
The symmetry used here is that of the exact inequality before
rounding.

\subsection{The independent intervals}
For \id{wide} and \id{prefix} start at \(-1\) in each cosine
and take width \(13/8\) through \(\Delta=.300\), \(53/32\)
through \(.400\), \(27/16\) above that or for mixed triples.
These cover the bounds in \proofref{widegeom} and
\eqref{polecap}. The mark box is \([0,10\Delta]^3\), with one
coordinate fixed to zero for a pole.

Add the upper triple cost of \proofref{widegeom} for an ordinary
triple. Add the negatives of the chosen lens supports where used.
Each is affine in the cosine, with mark terms in
\(1,u_j+u_k,u_j^2+u_k^2,u_ju_k\). For the triple table
use the minimum distance of each angular interval from \(.5\)
in \(s_0\), or the minimum shortfall from \(.5\) in \id{prefix}.
Round the resulting argument of the power up.
Allow nonnegative multiples of the Gram constraint and of the
separation slacks. For the latter the ordinary formula is
\[
        .5+.025(u_j+u_k)-(\id{rate}/10^5)u_j u_k-x_{jk}.
\]
For a pole edge use \(h/4+e u_j/(10\Delta)-x_{j*}\), with
constant and mark coefficient rounded up to multiples of \(10^{-8}\).
Discard a mark box if even its largest allowed cosine is below
the angular lower endpoint. The separation bounds increase in
each mark on these intervals.

At each angular corner take the tensor quadratic Bernstein
coefficients on the mark box. For instance, on \([l,h']\) the
coefficients of \(u^2\) are \(l^2,lh',(h')^2\), and those of
\(u\) are \(l,(l+h')/2,h'\). Nonpositivity of all coefficients
suffices by interpolation. Otherwise subdivide the marks or
bisect the angular box. A trial at a mark vertex can prompt
further subdivision. Passing the vertex trials alone never
certifies a box.

\subsection{The simplices}
For \id{pole} and \id{distant} use cosine intervals starting at
\(-1\) and ending at \(.5+a/4\), enlarged to \(h/4+e\) for
the mixed check. Work on the mark simplex with vertices
\(0,e_1,e_2,e_3\), replacing \(e_3\) by zero for a pole.
Write the barycentric vector as \(\xi\). Each quadratic in the
marks is \(\xi\tr B\xi\) for a symmetric matrix \(B\).
A linear function contributes the mean of its two vertex values
to entry \(ij\), and the product of two linear functions
contributes the mean of the two cross products. In particular
the penalty \(b(1-b)\) in \eqref{chord} has coefficient \(1/2\)
between a zero and a one.

For the negative endpoint lenses use tangents from
\eqref{lensder} on a grid of step \(1/4096\), rounding the line
coefficients up for nonnegative cosines. On negative cosines the
upper line is nonnegative by its signs. Take upper bounds for
curvature on the box, the chord for a positive part charged as
a cost and the corner bounds from \proofref{simplexgeom} for
ordinary triples. If the largest sum of the three cosines in
the box is at most \((9/U-3)/2\), the triple vanishes for
all heights. In this case \id{pole} removes the mixed derivative
allowance in \eqref{tripchord} before forming \(B\). Subtract
\(\lfloor K(220/3)\mu\rfloor\) units from the coefficient of
each monomial \(u_i u_j\), \(i<j\). Here \(220/3=(10/3)(24-2)\).
A cross monomial contributes half its coefficient to each of
the two symmetric off-diagonal entries before upward rounding.
These bounds give an upper matrix at each of the eight corners,
interpolated trilinearly. For the mixed triple use the uniform
cost already described.

The separation slacks with cosines set to their lower endpoints
are affine upper bounds on the slacks. If the maximum over the
mark vertices is negative, discard. If zero, it suffices to
keep the zero face. An edge with opposite signs can be split
at the rational crossing. The two resulting simplices cover
the parent. Transform matrices by the barycentric substitution
\(B\mapsto H\tr BH\), where each column of \(H\) gives a new
vertex in old coordinates. All weights are nonnegative, so
rounding up in this transformation and for the slack bounds
is valid.

We can add a separation slack times a nonnegative affine
function of the marks, specified by nonnegative vertex values.
Also each matrix entry may use its own nonnegative multiple
of the Gram constraint, constant across the angular box.
In the latter test solve the eight inequalities \(p_i+t q_i\le0\)
for one \(t\ge0\) by comparing all lower and upper bounds by
integer cross multiplication, checking \(p_i\le0\) when \(q_i=0\).
If every corrected entry is nonpositive then so is the quadratic
on the feasible set by interpolation and \(\xi_i\xi_j\ge0\).
Failure to certify the simplex leads to further mark subdivision
or a return to angular bisection.

\subsection{Arithmetic and termination}
Geometric tables use rational intervals. Radicals are enclosed
by integer square roots. The lens primitive uses the alternating
arctangent series after half-angle reduction. The subdivision
routines use signed 64-bit integers with 128-bit intermediate
products. For example the sum of the initial absolute maxima
of the coefficient arrays is checked below \(2^{57}\) for
independent intervals and \(2^{56}\) for simplices. For the
latter, each \(n_i|q_i|\) is bounded by twice the maximum of its
array, so the affine bound costs at most 13 times that maximum
in absolute value. In the simplex integration the coefficients
at power \(j\le25\) are bounded by \(2^j K\), and the numerators
before division are at most \(2^j K^2(2j)^2\). The replay enables assertions
and compiler checks for signed overflow, shifts and conversions
from floating point to integers.

Floating point can suggest a vector, a multiplier, a support
or a subdivision. Acceptance uses integer comparisons or
enclosing intervals. Exhausting an angular depth or node limit
without a certificate is a failure. All 96 domain tests on the
62 files succeeded. Together with the bounds above this proves
the pointwise inequalities used in \proofref{forms}.

\subsection{The pure sign and the scalar calculations}
The two packed tables in \eqref{pure} encode integers in
base \(2^{512}\), highest limb first. Read successive digits
from the low end in base \(2^{a+1}\), subtract \(2^a\) and
divide by \(b+1\), with \(a,b\) the width parameter and final
field of the table. Enumerate triples of exponents of total
degree at most the indicated degree with the first exponent
varying fastest, then the second. The two tables have 936
and 327 nonzero coefficients. The latter also agrees exactly
with the expansion of the 305 terms of \id{faceIIRaw} after
substituting \((1000000x+242577)/757423\) in each variable.
The combined \(\cW\) has 969 terms.

For \(\cW-e_3\) use degree 16 in each variable on \([-1,c_0]^3\)
and round up in units of \(2^{-45}\). At each box test the
Bernstein coefficients, allowing one common nonnegative multiple
of \(v\tr Gv\). The Bernstein coefficients of this affine function
are its values at the tensor nodes. The same ratio comparison
as above applies, this time over all nodes. This proves the
pure sign in Lemma~\ref{Q} in 1313 boxes with 1128 leaves.

For the scalar case checks use rational arithmetic with outward
rounding when limiting denominators. In particular, for \(d<2R\)
write \(z=1-d^2/(4R^2)\). Integration of the cross sections gives
\[
 C_R(d/2)=\frac{4\pi R^4}{3}z^{5/2}
      \sum_{j\ge0}\frac{\binom{2j}j}{4^j(2j+5)}z^j .
\]
For \(0<z\le1/2\) the tail from \(j=66\) is at most \(2z^{66}\).
Use Machin's identity for \(\pi\) and a mesh of \(10^{-24}\)
for the radical and cap bounds. In the slot calculation use an
upper endpoint for \(\sqrt8\) in the capacities and a lower one
in the distance inversion, with an upper cube root. Indeed both
\(W(d)\) at fixed \(d\) and \(M-(M-2)w^{1/3}\) at fixed \(w\)
increase weakly with \(M\). Use the lower endpoint for \(g\)
in \eqref{budget} before taking the tangent. Test convexity down
to the distance obtained by inverting the enlarged first capacity.
The one-variable supports in \eqref{supports} use exact dyadic
Bernstein subdivision to depth 13. The smallest bound on the
36 rectangles in Table~\ref{cuts}, rounded down, is
\(.00001296830234\) for \id{m370}. For the cover checks, split
each coordinate at every boundary, testing singleton endpoints
and open intervals separately. The ordering check also includes
absent sites. It checks 906,192 ordered patterns of
\(d_{23},\ldots,d_{28}\), then 2800 patterns of
\(d_{22},\ldots,d_{25}\) for the upper part of \proofref{shell}.

These calculations supply the scalar comparisons in
\S\S\ref{screen}--\ref{finish} and the remaining support bounds
in the certificate lemmas. This completes the proof of
Theorem~\ref{main}.

\section{Reproducibility}\label{replay}
\subsection{Volume certificates}
The archive \cite{Anc} contains the data, programs, Lean files and
instructions. The SHA-256 digest of \id{MANIFEST} is
\begin{verbatim}
b3ea40260abf58639b9f4a8244658a1b28a04c444fc38ecc4cf38657ae2c75ed
\end{verbatim}
Unpack the archive into a clean writable location. In the folder
containing \id{MANIFEST}, compare the first output below with this
digest, then check the files and run the verification.
\begin{verbatim}
sha256sum MANIFEST
sha256sum --quiet -c MANIFEST
nice -n 10 bash replay.sh all
\end{verbatim}
The script checks the file list and digests before loading local
modules and after removing its binaries. Keep output logs outside
the copy. It uses Bash on 64-bit Linux, Python 3.10 or later,
GNU g++ with C++20 and signed 128-bit integers, and the libraries
and tools listed in the \id{README}. All C++ builds disable
floating-point contraction. No optimization solver or Lean installation is
needed for this replay.

The mode \id{scalar} checks the pure sign, the small-displacement
calculation, the one-variable supports, the prices and the case
joins. It inventories the volume files and assumes their inequalities.
The mode \id{angles} verifies those inequalities. For example,
\id{pole/forms.py} constructs the two forms, \id{geometry.py} and
\id{verify\_vol.py} supply geometric bounds, and \id{verify.py}
calls \id{cube.cpp} for the domain tests. The mode \id{sample}
runs the scalar checks and nine volume files. The mode \id{all}
runs both complete parts.

The original runs on these 62 files recorded 61,918,208 angular
nodes and 1,141,649,709 mark tests over the 96 domains. The
per-file counts in \id{counts.tsv} were reproduced with the
supplied build flags. These counts describe the work and can
vary with the heuristics. The scalar programs check the case
cover, including the two-lens credit of \proofref{twolens}, and
repeat the test with individual rows removed.

\subsection{Li's inputs}
The volume replay reads six unmodified source files from
\cite{LiCode} as coefficient data. It checks the expansions, the
rational bound on \(\varepsilon_{\rm II}\), the pure sign and
the edge comparisons. There is a separate Lean check of the
local count and the marked inequalities.

We built all 1,752 modules of \cite{LiCode} with Lean 4.33.1 and
the locked external libraries. The driver's declaration audit
covered 49,290 entries including 35,245 theorems. It reported
no added axioms, nonstandard axiom dependencies or unsafe
declarations. The axiom report for
\id{SpherePacking.proposition\_2\_1} lists \id{propext},
\id{Classical.choice} and \id{Quot.sound}. The driver's
second pass, resubmitting the declarations to the Lean kernel
at trust level zero, is a further check.
This pass completed for all 1,752 modules. The kernel rejected a
deliberately invalid proof and accepted all 49,290 entries. Each of
the driver's 19 named axiom reports, including the one above, lists
exactly these three axioms. The supplementary comparisons of
statements and the traversal of dependencies also passed.

The six modules in \cite{Anc} compile against that build.
For the marked row in \proofref{external}, the theorem
\id{rhs\_bounds} gives the strict enclosure of \(\varepsilon_{\rm II}\)
and \id{Gstar\_named\_nonneg} gives \(G_*\ge0\).
The theorems \id{PY\_lower} and \id{Y\_lower} give
\(P-Y\ge.135949-E\) and \(Y\ge-.155143\), respectively.
The theorem \id{scalarRow} gives Li's scalar inequality (7.3) for row~II.
See \id{lean/README} for the build. The program \id{lean/check.py}
compares the six data files with the originals, compiles the modules
and requests axiom reports for a fixed list of declarations.
Each report lists exactly the same three axioms.
Before compiling, it screens the source text. Afterwards it
resubmits every compiled declaration to the Lean kernel without
loading the modules and compares the audited statements with
recorded digests.
The choice of marks from distances, the rotations, the bound
\(E\le9S/4\), the stronger slopes in \eqref{eb} and the volume proof
are outside these Lean modules.

\subsection{Jaswal's inputs}
We use the results of \cite{Jas} as specified in
\proofref{external}. The supplied programs do not recheck their proofs.

The scalar replay uses the headers in \id{scalar/windows.txt}
to check both Table~2 substitutions. To verify the identity of
the data, run \id{check\_windows.py} on the data ZIP from
\cite{JasData} as described in the \id{README}. It checks the
digest of that ZIP, then compares the SHA-256 digest and selected
header fields of each certificate with the recorded values.
This comparison does not verify the certificate inequalities.

\end{document}